\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=1.1in]{geometry}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathrsfs,microtype}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{spoke}{HTML}{165779}
\definecolor{rim}{HTML}{A2431C}
\usepackage{hyperref}
\hypersetup{colorlinks, linkcolor={red!50!black},citecolor={blue!50!black},urlcolor={blue!75!black}}

\numberwithin{equation}{section}
\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{mainthm}{Theorem A}
\newtheorem*{secondthm}{Theorem B}
\newtheorem*{thirdthm}{Theorem C}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\VV}{\mathcal V}
\newcommand{\Ah}{\mathbb A}
\newcommand{\bh}{\mathbf h}
\newcommand{\bp}{\mathbf p}
\newcommand{\Zhat}{\widehat{\Z}}
\newcommand{\fin}{\mathrm{fin}}
\newcommand{\Rset}{\mathcal R}
\newcommand{\test}{\mathcal A}
\newcommand{\vt}{\mathbf t}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\F}{\mathbb F}
\newcommand{\X}{\mathcal X}
\newcommand{\HH}{\mathcal H}
\newcommand{\C}{\mathcal C}
\newcommand{\B}{\mathcal B}
\newcommand{\Om}{\Omega}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\sone}{\mathbf 1}
\hypersetup{pdftitle={Manin's Conjecture and Height Zeta Functions on the Blow-up of Projective n-Space at n+2 Points},pdfauthor={JiaRui Fei},bookmarksdepth=2}

\begin{document}

\title[Height zeta functions on a blow-up of $\PP^n$]{Manin's Conjecture and Height Zeta Functions\\ on the Blow-up of $\PP^n$ at $n+2$ Points}
\author{JiaRui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\date{}

\begin{abstract}
We prove Manin's conjecture with Peyre's constant for the blow-up of $\PP^n_\Q$ at $n+2$ rational points in linear general position, for all $n\ge2$. We omit the exceptional divisors and the strict transforms of the hyperplanes through $n$ centres. For H\"older metrics the count is $B$ times a polynomial of degree $n+2$ in $\log B$, with a power-saving error. We compute the second coefficient by local integrals. In type $A_n$ cluster coordinates, the product of the side minors of a polygon bounds the lattice count and gives the real volume density. We use this to prove Peyre's multiheight formula with adelic equidistribution. Averaging along extremal rays gives meromorphic continuation of the height zeta function and a counting formula for every big line bundle. On proper subvarieties the main term is determined by rational fibres of forgetful maps.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section*{Introduction}
Let $X=X_n^{n+2}$ be the blow-up of $\PP^n_\Q$ at $n+2$ rational
points in linear general position, where $n\ge2$. Let $U$ be the
complement of the exceptional divisors and the strict transforms of
the hyperplanes spanned by $n$ centres. For an anticanonical height
$H$ we count
\[ N_H(B)=\#\{P\in U(\Q):H(P)\le B\}. \]
The Picard rank is $r=n+3$, so Manin's conjecture predicts growth
of order $B(\log B)^{r-1}$ \cite{BM,FMT,P03}. The strict transform of a line
through two centres has anticanonical degree $3-n$. The anticanonical
class is big in all dimensions and fails to be nef for $n\ge4$.

An \emph{adelic metric} consists of continuous local norms induced
by one integral model outside finitely many places. It is
\emph{H\"older} if the norm of each local algebraic frame is
locally H\"older continuous in local coordinates.

\begin{mainthm}
For every adelic metric on $-K_X$ we have
$N_H(B)\sim c_H B(\log B)^{r-1}$ with Peyre's constant $c_H$.
The points equidistribute for the normalized Tamagawa measure.
For a H\"older metric there are a polynomial $P_H$ of degree
$r-1$ and $\delta>0$ such that
\[ N_H(B)=B P_H(\log B)+O_{n,H}(B^{1-\delta}). \]
\end{mainthm}

\subsection*{Local conditions}
We use $H(P)=\prod_v\|s\|_v^{-1}$ for any nonzero rational
vector $s$ in the fibre at $P$, with $|p|_p=p^{-1}$.
Continuous semialgebraic norms at infinity are H\"older by the
\L ojasiewicz inequality \cite[Theorem~2.12]{Coste}. At the primes
locally constant norms suffice.

Write $X(\Ah_\Q)=\prod_v X(\Q_v)$, with $\Q_\infty=\R$. In local
coordinates $w_1,\ldots,w_n$ let $\dd\tau_{v,H}$ be the norm of
$(\mathrm dw_1\wedge\cdots\wedge\mathrm dw_n)^{-1}$ times additive
Haar measure, using Lebesgue measure at infinity and giving
$\Z_p$ mass one at $p$. Here the \emph{Tamagawa measure}
and Peyre's constant are
\[ \tau_H=\tau_{\infty,H}\otimes\prod_p(1-p^{-1})^r\tau_{p,H}, \qquad c_H=\alpha\,\tau_H(X(\Ah_\Q)),\qquad \alpha=\frac1{2^{n+1}(n+1)!(n+1)}. \]

Use the smooth proper model $\X$ over $\Z$ of Section~\ref{sec:integral}.
For integers $q\ge1$ let $[C]_q\subset\X(\Zhat)=\prod_p X(\Q_p)$ be the
inverse image of $C\subset\X(\Z/q\Z)$, with no restriction when
$q=1$. For a fixed semialgebraic set $\test_\infty\subset X(\R)$
write $\test=\test_\infty\times[C]_q$. Let $N_H(B;\test)$ count
only points $P\in\test$, using the diagonal embedding.

For H\"older metrics there is a $\delta>0$ such that uniformly in $q,C$
\begin{equation}\label{eq:uniform}
 N_H(B;\test)=B\sum_{j=0}^{r-1}c_j(\test)(\log B)^{r-1-j}
                     +O(q B^{1-\delta}),
\end{equation}
where $c_0(\test)=\alpha\,\tau_H(\test)$ and
$c_j(\test)\ll(\log(2q))^j$. For $c_1$ we give a local formula
(Theorem~\ref{thm:second}) and the sharp bound $O(\log\log(3q))$
(Corollary~\ref{cor:loglog}). Proposition~\ref{prop:low} evaluates
the real integral for the reference height \eqref{eq:h} when $n=2,3$.
With $T=\log B$ we get
\begin{equation}\label{eq:distribution}
 \frac{N_H(B;\test)}{N_H(B)}
 =\frac{\tau_H(\test)}{\tau_H(X(\Ah_\Q))}
 +O\left(\frac{\log\log(3q)}{T}+\frac{\log^2(2q)}{T^2}\right).
\end{equation}
Thus if $\log q=o(\log B)$ the distributions modulo $q$ of the
points and of the normalized Tamagawa measure approach one another
in total variation. Implied constants may depend on $n$, the
metrics and the fixed real condition.

\subsection*{Multiheights}
Give $\VV=\operatorname{Hom}(\Pic X,\R)$ the Lebesgue measure
$\dd y$ for which the dual Picard lattice has covolume one. Set
$\lambda(y)=y(-K_X)$ and $\nu(K)=\int_K e^{\lambda(y)}\dd y$
for bounded Borel $K\subset\VV$. Choose adelic metrics on a basis
of $\Pic X$. The logarithmic heights define the \emph{multiheight}
$\bh(P)\in\VV$ by evaluation on that basis. The induced
anticanonical height satisfies $\log H(P)=\lambda(\bh(P))$.

Let $\C\subset\VV$ be the dual of the effective cone. For
$\vt\in\VV$ write $\Delta(\vt)=\min_D\vt([D])$ over components $D$
of $X\setminus U$. Their classes generate the effective cone, so
inside $\C$ this minimum is comparable to the distance to its boundary.

\begin{secondthm}
Suppose $\partial K$ has Lebesgue measure zero. For every Borel
set $\test\subset X(\Ah_\Q)$ with $\tau_H(\partial\test)=0$, as
$\Delta(\vt)\to\infty$ we have
\[ \#\{P\in X(\Q):\bh(P)-\vt\in K,\ P\in\test\} =e^{\lambda(\vt)}\bigl(\nu(K)\tau_H(\test)+o(1)\bigr). \]
If the metrics on the basis are H\"older and $K$ is a polytope,
then for $\test=\test_\infty\times[C]_q$ the $o(1)$ is
\[ O\left(\min\{1,q e^{-\Delta(\vt)/2}\}^{\delta}\right) \]
for some $\delta>0$, uniformly in $q$ and $C$.
\end{secondthm}

Taking $\vt=u\log B$ with $u$ interior to $\C$ gives Peyre's
formula \cite[Question~4.8]{Beyond}, with a power saving for
fixed $q$ in the quantitative case. For $\nu(K)>0$ we obtain
equidistribution as in \cite[4.10]{Beyond}.

Each removed component is disjoint from some exceptional divisor
$E_i$. The $E_i$-height on it is bounded while $\vt(E_i)\to\infty$,
so Theorem~B eventually counts only points of $U$. For Theorem~A,
every nonempty Zariski open part of each removed divisor contributes
$\gg B^{n/(n-1)}$ points (Section~\ref{sec:end}).

\subsection*{Big line bundles}
For a big line bundle $D$ let $a_D$ be the least $a$ for which
$aD+K_X$ lies in the effective cone. Let $b_D$ be the codimension
of the smallest face containing that class. These are the usual
exponents in the Batyrev--Manin conjecture \cite{BM,BT}.
Let $N_D(B)$ count points of $U(\Q)$ of height $H_D\le B$.

\begin{thirdthm}
For every continuous adelic metric on $D$ there is a constant
$c_D>0$ such that $N_D(B)\sim c_D B^{a_D}(\log B)^{b_D-1}$.
For a H\"older metric there are $\delta_D>0$ and a polynomial $P_D$
of degree $b_D-1$ such that
\[ N_D(B)=B^{a_D}P_D(\log B)+O(B^{a_D-\delta_D}). \]
\end{thirdthm}

For $D=-K_X$ we have $a_D=1$, $b_D=r$. Theorem~\ref{thm:zeta}
gives the analytic continuation underlying Theorems~A and~C,
and \eqref{eq:poly} expresses $P_D$ by a residue.

Regard $U$ as the space of $r$ distinct ordered points of $\PP^1$
up to projective equivalence. For a proper closed subvariety
$Y\subset U$, let $h$ be the largest number of labels one can
forget so that $Y$ contains a fibre over a rational point,
taking $h=0$ if there is no such fibre.
For $h\ge1$ the anticanonical count on $Y$ has order $B(\log B)^{h-1}$,
with leading coefficient the sum over all such $h$-dimensional
fibres. Otherwise the count is $O(B^{1-\delta})$ for some
$\delta>0$ (Theorem~\ref{thm:subvariety}).

\subsection*{Related work}
For $n=2$ we recover the split quintic del Pezzo surface.
De la Bret\`eche~\cite{B02} proved the asymptotic over $\Q$.
See also Browning~\cite{Bro} and Bernert--Derenthal~\cite{BD}.
Bernert, Derenthal and Wilsch~\cite[Theorem~1.7]{BDW} proved equidistribution
for every anticanonical height on split quintic del Pezzo surfaces
over number fields. For the height in \cite[(1.1)]{BD}, Theorem~A
gives a quartic polynomial with a power-saving remainder. We verify
the equality of the heights in Appendix~\ref{app:low}.

For $n=3$ the quadrics through the five centres give a small
resolution of the Segre cubic \cite[Proposition~3.4]{Man}.
De la Bret\`eche~\cite{B07} proved the counting asymptotic
on the cubic. In Appendix~\ref{app:low} we compare the two
normalizations of the height and the real measure.

For toric varieties, Batyrev and Tschinkel~\cite{BT} studied the
height zeta function for arbitrary big line bundles. Chambert-Loir
and Tschinkel~\cite{CLT} obtained power-saving error terms.
Bongiorno~\cite{Bong} proved a multiheight estimate with a power
saving for natural metrics on smooth projective split toric
varieties over $\Q$. For the split quintic surface over finite
fields, Bernert, Faisant and Glas~\cite[Theorem~A]{BFG} count
morphisms of prescribed multidegree from a fixed smooth projective curve.

For the blow-up of the plane at five points, the proof in
\cite{Fei} uses two conic pencils and a seed of type $D_4$. Here
the Pl\"ucker relations give a single plane lattice in every dimension.
Theorem~\ref{thm:second} has a counterpart for the split quartic
surface in \cite[Proposition~7.1]{Fei}, where the sixteen lines
play the role of our boundary divisors.

\subsection*{Two coordinate systems on the Pl\"ucker cone}
The Cox ring of $X$ is the homogeneous coordinate ring of
$\Gr(2,r)$ \cite[Remark~3.9]{CT}. Its cluster algebra has type $A_n$ \cite[Section~12.2]{FZ}, \cite{Scott}. Write
$p_{ij}=-p_{ji}$ for the oriented Pl\"ucker coordinates and $p_{ii}=0$.
In a convex $r$-gon the diagonals of a triangulation form a cluster.
Adjoining the sides, called \emph{frozen variables}, gives an
\emph{extended cluster}. We do not invert the frozen variables in
the Cox ring. A flip in a quadrilateral with vertices
$a,b,i,j$ in that order exchanges the two diagonals by the relation
\[ p_{ai}p_{bj}=p_{ab}p_{ij}+p_{aj}p_{bi}. \]

To count integral lifts we first choose a smallest absolute minor and
relabel so that $d=p_{12}>0$, changing the overall sign if needed.
The minors $x_j=p_{1j}$ and $y_j=p_{2j}$ for $j\ge3$, together with $d$,
give coordinates on the chart $p_{12}\ne0$ of the affine cone.
They cannot form an extended cluster in any cyclic order. Two
of the other labels lie on the same arc between $1$ and $2$,
giving crossing segments. The Pl\"ucker relation reads
\[ d p_{ij}=x_i y_j-x_j y_i\qquad(i,j\ge3). \]
Section~\ref{sec:integral} places the $n+1$ vectors $(x_j,y_j)$
in one lattice of determinant $d$, with $|x_j|,|y_j|\ge d$.

Nearly equal slopes can cause cancellation in this formula.
For real volume we order the labels other than $1$ by $y_j/x_j$,
giving $2$ slope zero. Draw all diagonals from $1$ in the
polygon with $1$ followed by this order (Figure~\ref{fig:hexagon}). In this \emph{fan
triangulation} every absolute minor is a positive Laurent polynomial
in the absolute values of the extended cluster. Relabelling can
change the frozen variables, whereas flips keep the sides fixed.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.08, every node/.style={font=\small},
    radial/.style={spoke,line width=0.95pt},
    other/.style={rim,line width=0.95pt}]
  \foreach \i/\a in {1/150,2/90,3/30,4/-30,5/-90,6/-150}{
    \coordinate (A\i) at (\a:1.22);
    \node at (\a:1.48) {$\i$};
  }
  \draw[gray!85,densely dashed] (A3)--(A4)--(A5)--(A6);
  \foreach \i in {3,4,5,6}{
    \draw[radial] (A1)--(A\i);
    \draw[other] (A2)--(A\i);
  }
  \draw[line width=1.45pt] (A1)--(A2);
  \foreach \i in {1,...,6} \fill (A\i) circle (1.55pt);
  \node at (0,-1.96) {Minors incident to $1$ or $2$};
  \begin{scope}[xshift=6.1cm]
    \foreach \i/\a in {1/150,3/90,5/30,2/-30,4/-90,6/-150}{
      \coordinate (B\i) at (\a:1.22);
      \node at (\a:1.48) {$\i$};
    }
    \foreach \i in {2,...,6} \draw[radial] (B1)--(B\i);
    \draw[other] (B3)--(B5)--(B2)--(B4)--(B6);
    \foreach \i in {1,...,6} \fill (B\i) circle (1.55pt);
    \node at (0,-1.96) {Fan in slope order};
  \end{scope}
\end{tikzpicture}
\caption{Two sets of nine coordinates for $X_3^5$. Solid segments
represent the chosen minors. On the right the slopes increase in
the order $3,5,2,4,6$. The diagonals $15,12,14$ form the cluster.}
\label{fig:hexagon}
\end{figure}

The product of the absolute side minors links the count of integral
lifts to the real volume. Inserting a vertex replaces one side by
two. We bound the number of choices for the new column by a constant
times the ratio of the new product to the old one. These ratios
telescope.
In the positive fan the same product is the density of the real
measure in logarithmic coordinates. Thus we obtain a uniform
volume bound even for nearly parallel vectors
(Section~\ref{sec:box}).

Several minors can be comparable to $d$. Counting one coordinate
at a time can then give an error as large as the main term.
We count along a shortest vector and average over the lattices
of determinant $d$ in Section~\ref{sec:sieve}. This gives a saving
even when all minors are comparable and leads to Theorem~B in
Section~\ref{sec:multi}.

The lower coefficients of $P_H$ require information near the
boundary of the cone, where the smallest minor may stay bounded.
In Section~\ref{sec:direction} we leave some entries of the matrix
fixed and sum over the others. Scaling one column or changing
one row translates the multiheight along an extremal ray while
fixing the point of $X$. After weighting by $H^{-1}$, integration
of a derivative along this ray gives zero. The direction can vary
from one region to another. Since the derivatives commute, their product gives a single
estimate on the whole cone. Under the Laplace transform
these derivatives become the linear factors that remove the poles
of the height zeta function (Section~\ref{sec:zeta}). We return to
the side products in Section~\ref{sec:second}.

\section{Heights and integral coordinates}\label{sec:integral}
\subsection{The reference height}
We use $k=n+1$, $m=n+2$ and $r=n+3$ for the number of
homogeneous coordinates, the number of centres and the Picard rank,
respectively. A projective change of coordinates over $\Q$ takes the centres to the coordinate
points and $(1:\cdots:1)$, in that order. We use this frame throughout. Let $L$ denote the pullback of the hyperplane class
and $E_i$ the exceptional divisor of the $i$th point. Then
\[ \Pic X=\Z L\oplus\bigoplus_{i=1}^m\Z E_i,\qquad -K_X=(n+1)L-(n-1)\sum_{i=1}^m E_i. \]
Append $z_m=0$ to the
coordinates $(z_1:\cdots:z_{m-1})$ on $\PP^n$. The hyperplane
through all the centres except $i,j$ has equation $z_i=z_j$. Thus
$U$ is the locus where the $m$ values are distinct.

Let $R(z)=\max_{j,l}|z_j-z_l|$, and let $R_i(z)$ be the
same maximum after omitting $i$. For integral $z$ let $g_i(z)$ be the
positive gcd of the differences after omitting $i$, and write
$G(z)=\prod_i g_i(z)$. For $P\in U(\Q)$ choose \emph{primitive} integral
coordinates $z$, meaning that $\gcd(z_1,\ldots,z_{m-1})=1$. We use the
\emph{reference height}
\begin{equation}\label{eq:h}
 H_0(P)=\frac{h(z)}{G(z)^{n-1}},\qquad
 h(z)=R(z)^{n+1}\prod_{i=1}^m\left(\frac{R_i(z)}{R(z)}\right)^{n-1}.
\end{equation}
To see which metric this defines, let $\X$ be the blow-up of
$\PP^n_{\Z}$ along the same disjoint sections. All the differences
generate $L$. Those omitting $i$ generate the ideal of the $i$th
section, twisted by $L$, and hence generate $L-E_i$ on $\X$. With
the maximum norm their projective heights are $R$ and $R_i/g_i$.
Applying the formula for $-K_X$ to the resulting metrics on $L$
and $E_i=L-(L-E_i)$ gives \eqref{eq:h}. In particular the
metric extends across the boundary, is continuous at infinity and
is the model metric at every prime. The formula also applies off
the centres when some values repeat.

Let $\bh_0$ denote the reference multiheight given by these metrics
on $L$ and $L-E_i$. For a primitive representative $z$ we have
\[ \bh_0(P)(L)=\log R(z),\qquad \bh_0(P)(E_i)=\log\big(g_i(z)R(z)/R_i(z)\big). \]
Any system of adelic metrics as in Theorem~B gives
$\bh(P)=\bh_0(P)+\sum_v b_v(P)$, where the entries of $b_v$ are the
logarithms of the ratios of the reference norms to the given norms
on a basis. These continuous functions are bounded by compactness,
and almost all vanish. In Theorem~A we can also write the height in
this form. Indeed $H=H_0\prod_v f_v$ for the corresponding norm
ratios on $-K_X$, so we may take $b_v=(\log f_v)y_0$ for any
$y_0\in\VV$ with $\lambda(y_0)=1$. In either case, writing
$\tau_{v,0}=\tau_{v,H_0}$, we have
$\dd\tau_{v,H}=e^{-\lambda(b_v)}\dd\tau_{v,0}$.

On $U(\R)$ set $z_1=1$, $z_m=0$ and write $\dd z=\dd z_2\cdots\dd z_{m-1}$.
The affine trivialization of $-K_{\PP^n}$ identifies the inverse
coordinate form with $z_1^{n+1}$ up to sign. On pulling back away
from the centres, the local height factors above give
$\dd\tau_{\infty,0}=\dd z/h(z)$. The omitted divisors have measure
zero. At $p$ each residue class modulo $p^e$ on $\X$ has mass
$p^{-en}$ by smoothness.

\subsection{Integral lifts}
We call $1,\ldots,m$ the finite labels and distinguish the label $r$.
Write $D_{ij}$ for the divisor of the Cox generator $p_{ij}$.
Then $D_{ir}=E_i$. For finite $i\ne j$, the strict transform
$D_{ij}$ of $z_i=z_j$ has class $L-\sum_{l\ne i,j}E_l$ with the
sum over finite labels.
By a \emph{Pl\"ucker array} $\bp=(p_{ij})$ we mean an alternating array
satisfying the Pl\"ucker relations. For such an array over $\R$ or
$\Q$ with all off-diagonal entries nonzero write
\begin{equation}\label{eq:z}
 a_i=p_{ir},\quad A=\prod_{i=1}^m a_i,\qquad
 Z_j-Z_l=p_{jl}\prod_{i\ne j,l}a_i,\quad Z_m=0 .
\end{equation}
Here and below a product of $a_i$ is over finite labels.
For $j,l\ne i$ define
\[ W_{i,jl}=p_{jl}\prod_{b\ne i,j,l}a_b,\qquad Z_j-Z_l=a_iW_{i,jl}. \]
The differences defining $Z$ and those in each $W_i$ are additive by the Pl\"ucker relations involving $r$. For
example, multiply the relation on $j,l,t,r$ by
$\prod_{b\ne i,j,l,t}a_b$ to obtain
$W_{i,jl}+W_{i,lt}=W_{i,jt}$. This also works over any residue ring.
Over $\R$ or $\Q$ the point $P(\bp)\in U$ with coordinates $Z$
is well defined when the off-diagonal minors are nonzero. We call
$\bp$ a \emph{lift} of $P(\bp)$. On the real cone we extend $\bh_0$ by
\[ \bh_0(\bp)(L)=\log R(Z),\qquad \bh_0(\bp)(E_i)=\log\big(|a_i|R(Z)/R_i(Z)\big). \]
Then $\HH(\bp)=\exp(\lambda(\bh_0(\bp)))=h(Z)/|A|^{n-1}$.

We call an integral array \emph{admissible at a prime $\ell$}
if modulo $\ell$ it consists of the minors of a rank two matrix
with nonzero columns, at most $n$ finite columns in any direction
in $\PP^1(\F_\ell)$, and at most one in the direction of $r$.
An integral Pl\"ucker array is \emph{admissible} if this holds at every prime.
Equivalently, for a Pl\"ucker array modulo $\ell$, each of the
vectors $Z,W_1,\ldots,W_m$ must be nonzero. Indeed, if two $a_i$
vanish then $Z=0$ and admissibility fails. In the remaining cases a
nonzero $p_{ir}$ reconstructs a rank two matrix. If no $a_i$ vanishes,
all columns are nonzero and $W_i=0$ precisely when the other $m-1$
finite directions coincide. If only $a_i$ vanishes, all $Z_j$ with
$j\ne i$ agree. Then $Z\ne0$ is equivalent to $p_{ij}\ne0$ for every
$j\ne i,r$, and ensures $W_b\ne0$ for $b\ne i$. The last condition
$W_i\ne0$ again excludes coincidence of the other $m-1$ directions.

\begin{lemma}\label{lem:lift}
Every $P\in U(\Q)$ has exactly $2^r$ admissible integral lifts.
We obtain them by
choosing either primitive representative $z$ and independent signs
$a_i=\pm g_i(z)$, then taking
\[ p_{ir}=a_i,\qquad p_{ij}=a_i a_j(z_i-z_j)/A. \]
At every lift $\bh_0(\bp)=\bh_0(P)$.
\end{lemma}
\begin{proof}
The $g_i$ are pairwise coprime. Indeed, a prime dividing two of
them would make all $z_i$ equal modulo that prime, contrary to
primitivity. This proves integrality of the stated minors. The
Pl\"ucker relations follow by substitution. We recover $Z=z$ and
$W_{i,jl}=(z_j-z_l)/a_i$. These vectors are primitive, giving
admissibility by the criterion above. Conversely that criterion
gives a primitive $Z$ and primitive $W_i$ over $\Z$, hence
$g_i(Z)=|a_i|$. Formula~\eqref{eq:z} recovers all the minors.
There are two choices for $Z$ and $2^m$ choices for the signs. The
multiheight identity follows from its definition.
\end{proof}

\begin{remark}
For $n\ge4$ the reference metric avoids a difficulty with using
anticanonical monomials as projective coordinates. Each such monomial
uses every label twice by the grading in Section~\ref{sec:local}.
For $n=4$ take $z=(2,4,6,1,3,0)$. All $g_i$ are one, but four of
the seven columns have the same direction modulo two. Every monomial
contains an edge between two of these four labels, since the other
three provide only six incidences. Thus all the monomials are even.
\end{remark}

\subsection{A common plane lattice}
\begin{lemma}\label{lem:matrix}
Choose an ordered pair of labels and temporarily number them $1,2$.
The distinguished label moves with the renumbering. If $p_{12}=d>0$,
there is a unique representation of an admissible array by the minors
of
\[ v_1=(1,0),\qquad v_2=(a,d),\quad 0\le a<d,\qquad v_j=(u_j,x_j)\quad (3\le j\le r) \]
with integral entries. Here $\gcd(a,d)=1$ and the last $k$ vectors are
primitive. Writing $y_j=p_{2j}$, we have
\begin{equation}\label{eq:lattice}
 x_j=p_{1j},\qquad y_j=a x_j-d u_j,\qquad
 p_{jl}=(x_jy_l-x_ly_j)/d .
\end{equation}
\end{lemma}
\begin{proof}
No prime divides all the $p_{1i}$, since the first column is nonzero
in a matrix of rank two at every prime. Choose $c_i\in\Z$ with
$\sum_i c_i p_{1i}=1$. The columns $(\sum_i c_i p_{ji},p_{1j})$
have the required minors by the Pl\"ucker identities. Any other
first coordinates differ from these by a common integral multiple of
the second coordinates, by the same B\'ezout identity. The interval
for $a$ selects one shear. Nonzero reduction everywhere gives
primitivity.
\end{proof}

By \eqref{eq:lattice} the map $(u,x)\mapsto(x,ax-du)$ identifies $\Z^2$ with the lattice
\[ \Lambda_{a,d}=\{(x,y)\in\Z^2:y\equiv ax\bmod d\},\qquad \det\Lambda_{a,d}=d. \]
Consequently each $(x_j,y_j)$ is primitive \emph{in this lattice}.
The simultaneous sign change $\bp\mapsto-\bp$ multiplies all $Z_j$ by
$(-1)^{m-1}$ and preserves admissibility. All $2^r$ lifts of a point
have the same absolute minors. For each pair exactly $2^{r-1}$
lifts have positive minor on that pair.

\section{Local densities and the effective cone}\label{sec:local}
\subsection{Reduction modulo prime powers}
We count lifts on the integral model, including classes reducing to
an exceptional divisor. We denote the residue ring by $R_q=\Z/q\Z$.
A vector over this ring is \emph{primitive} if its entries generate the
unit ideal. In the following proof $q$ is a prime power, so at least
one entry of such a vector is a unit.

\begin{lemma}\label{lem:local}
Let $q=\ell^e$ for a prime $\ell$ and $e\ge1$. Choose all $2m$ entries
of $v_2,\ldots,v_r$ uniformly modulo $q$, with $v_1=(1,0)$ fixed.
For any subset $C\subset\X(R_q)$, the probability of admissibility
at $\ell$ and reduction into $C$ is
\[ (1-\ell^{-1})^r\,\#C/q^n . \]
In particular, the probability of admissibility is
$\sigma_\ell=(1-\ell^{-1})^r\tau_{\ell,0}(X(\Q_\ell))=1+O_n(\ell^{-2})$,
independently of the numbering.
\end{lemma}
\begin{proof}
Use the original labels to read the minors. For base coordinates $Z$ with
$Z_m=0$ write $Z_{jl}=Z_j-Z_l$. The model $\X$ is the closure of the graph of all
projections from the centres. An $R_q$-point can be described by a
primitive base vector and $m$ primitive projected vectors $W_i$, each
taken up to a unit. Write the latter in difference coordinates
$W_{i,jl}$ with $j,l\ne i$, so that $W_{i,jl}+W_{i,lt}=W_{i,jt}$.
The incidence conditions are
\begin{equation}\label{eq:inc}
 Z_{jl}=a_i W_{i,jl}\quad (j,l\ne i)
\end{equation}
for scalars $a_i$ uniquely determined by the representatives.
Indeed, choose a unit entry of $W_i$. On this affine chart the
equations say that all other generators of the centre ideal are
multiples of the chosen generator with the prescribed ratios.
These are the usual blow-up charts, since an independent set of the
differences is a system of coordinates at that centre. Away from it
the projection is determined. The centres are disjoint, so the
conditions suffice simultaneously. At most one $a_i$ is a nonunit,
since a nonunit means reduction to the $i$th centre.

We claim that Pl\"ucker arrays over $R_q$ whose reductions are
admissible at $\ell$ correspond bijectively to the choices of all
$r$ representatives. The formulas of Section~\ref{sec:integral} give the representatives
$Z,W_i$ directly from the array. They satisfy \eqref{eq:inc} and
are primitive by the criterion modulo $\ell$. This construction
commutes with reduction of global integral lifts.

Conversely, take $p_{ir}=a_i$. When the product multiplying $p_{jl}$
in \eqref{eq:z} is a unit, use that equation to recover $p_{jl}$.
Otherwise it contains the unique nonunit $a_i$. Use the formula
for $W_{i,jl}$ instead, whose product now consists of units.
Equation~\eqref{eq:inc} restores the base differences, and division
by each unit $a_b$ restores all remaining projected vectors.

For a triple $j,l,t$ the Pl\"ucker relation involving $r$ is
$p_{jl}a_t+p_{lt}a_j=p_{jt}a_l$. If the product of the $a_b$ outside
the triple is a unit, use $Z_{jl}+Z_{lt}=Z_{jt}$. Otherwise
use additivity of $W_i$ for the unique nonunit outside the triple.
A unit minor $p_{br}$ reconstructs a matrix and gives all remaining
relations. Primitivity of the representatives now gives admissibility,
including when $a_i=0$ in $R_q$.

There are $\varphi(q)^r$ choices of representatives over each point,
where $\varphi$ is Euler's totient. For any prescribed first label the
minors incident to it generate the unit ideal. The B\'ezout construction
of Lemma~\ref{lem:matrix} works over $R_q$ and gives exactly $q$
matrices per array, one for each shear, with the first column fixed.
The required proportion is therefore
\[ q\varphi(q)^r\#C/q^{2m}=(1-\ell^{-1})^r\#C/q^n. \]
Finally, replacing $m$ points by $m$ copies of $\PP^{n-1}$ gives
$\#\X(\F_\ell)=1+r(\ell+\cdots+\ell^{n-1})+\ell^n$.
Consequently
\[ \tau_{\ell,0}(X(\Q_\ell))=1+r\sum_{j=1}^{n-1}\ell^{-j}+\ell^{-n}. \]
This also proves absolute convergence of the product defining $c_H$.
\end{proof}

\subsection{Real volume in height coordinates}
Write $w=(w_\ell)_\ell\in\X(\Zhat)$ and
$\tau_{\fin,0}=\prod_\ell(1-\ell^{-1})^r\tau_{\ell,0}$.
For a real lift $\bp$ define
\[ y(\bp,w)=\bh_0(\bp)+b_\infty(P(\bp))+\sum_\ell b_\ell(w_\ell)\in\VV. \]
For an admissible integral lift and the diagonal image of $P(\bp)$
at the primes, this is $\bh(P(\bp))$.

For an integer $d=p_{12}>0$ there are $d$ choices of $a$ in
Lemma~\ref{lem:matrix} before imposing the local conditions. Each of the $k$ remaining
columns ranges over a lattice of covolume $d$. This suggests the
following measure on the real cone, allowing either sign of $d$.
\begin{equation}\label{eq:measure}
 \dd\Om=|d|^{1-k}\dd d\prod_{j=3}^r\dd x_j\dd y_j,
 \qquad d=p_{12},\quad x_j=p_{1j},\quad y_j=p_{2j}.
\end{equation}
Here we take absolute differentials. This measure is independent
of the chosen pair. For example, replacing $2$ by $3$ exchanges $d,x_3$ and
replaces $y_3$ by $-y_3$. For each $j\ge4$ the new second coordinate
is $(x_3y_j-x_jy_3)/d$. The Jacobian $|x_3/d|^{k-1}$ cancels the
change in the weight. Such replacements and permutations suffice.
Write $\dd\Pi=\dd\Om\dd\tau_{\fin,0}$.

With the original labels, the real lifts above a point $z$ normalized
by $z_1=1$, $z_m=0$ have independent parameters $t=Z_1$ and $a_1,\ldots,a_m$
in $\R^\times$. Indeed
\[ p_{ir}=a_i,\qquad p_{ij}=t a_i a_j(z_i-z_j)/A\quad(i,j\le m). \]
Let $\rho\in\VV$ have coordinates
$\rho(L)=\log|t|$ and $\rho(E_i)=\log|a_i|$. On each of the
$2^r$ sign choices we claim that
\begin{equation}\label{eq:jac}
 \dd\Om=e^{\lambda(\rho)}\dd\rho\dd z,\qquad
 \dd\Pi=e^{\lambda(y)}\dd y\dd\tau_H(z,w).
\end{equation}
Here $y=y(\bp,w)$ and $\tau_H$ uses the metric of the relevant count.
To see the first identity, take the pair $(r,m)$ in \eqref{eq:measure}.
Then $d=-a_m$ and $x_j=-a_j$ for $j<m$. At fixed $a_i$, the
$k$ remaining coordinates $p_{mj}=-t a_m a_j z_j/A$ have absolute
Jacobian $|t|^{k-1}\prod_{j<m}|a_m a_j/A|$ in $t,z_2,\ldots,z_{m-1}$.
Multiplying by $|a_m|^{1-k}$ and changing to logarithms gives
$|t|^k|A|^{2-k}=e^{\lambda(\rho)}$ as the density.

At fixed $z,w$ we have a translation
\[ y=\rho+\gamma(z)+b_\infty(z)+\sum_\ell b_\ell(w_\ell),\qquad \gamma(L)=\log R(z),\quad \gamma(E_i)=\log\big(R(z)/R_i(z)\big). \]
Since $e^{\lambda(\gamma)}=h(z)$ and
$\dd\tau_{\infty,0}=\dd z/h(z)$, the change in the exponential
accounts for all the local norms. This proves the second identity
without differentiating any metric.

\subsection{The cone factor}
Write $\ell_{ij}(y)=y([D_{ij}])$ for $i\ne j$.
Introduce coordinates $s_1,\ldots,s_r$ on $\VV$ by
$y(E_i)=s_i+s_r$ and $y(L)=\sum_{i=1}^m s_i+n s_r$.
Subtracting the sum of the $E_i$ coordinates from the $L$ coordinate leaves
$-2s_r$. The measure giving the dual Picard lattice covolume one is
therefore $2\dd s$, with $\dd s=\dd s_1\cdots\dd s_r$. We obtain
$\ell_{ij}(y)=s_i+s_j$. The degrees of the Cox ring generators
span the effective cone, so $\C=\{s:s_i+s_j\ge0\text{ for }i<j\}$
and $\Delta(\vt)=\min_{i<j}\ell_{ij}(\vt)$. Since $\lambda(y)=2\sum_i s_i$
is strictly positive on $\C\setminus\{0\}$, the class $-K_X$ is big.

In the normalization of \cite[Definition~4.8]{P03}, write $\alpha$
for $r$ times the volume of the part of $\C$ with $\lambda\le1$.
Equivalently, the pushforward of $2\dd s$ on $\C$ to $\lambda\ge0$
is $\alpha\lambda^{r-1}\dd\lambda$. At most one $s_i$ is negative.
If $s_i=-u<0$ then $s_j=u+t_j$ for $j\ne i$, with $t_j\ge0$,
and $\lambda=2((r-2)u+\sum_{j\ne i}t_j)$. The change has absolute
determinant one, so each such region contributes $1/(r-2)$ times
the volume from the positive orthant. Hence
\[ \alpha=\frac{2^{1-r}}{(r-1)!}\left(1+\frac r{r-2}\right) =\frac1{2^{n+1}(n+1)!(n+1)}. \]

For Peyre's remaining factors \cite{P95,P03},
the Picard group has the same basis over $\overline\Q$ as over $\Q$,
so $\# H^1(\Q,\Pic X_{\overline\Q})=1$. Rationality gives weak approximation,
$\operatorname{Br}X=\operatorname{Br}\Q$ and
$H^1(X,\mathcal O_X)=H^2(X,\mathcal O_X)=0$. Together with bigness
and the description of the effective cone, this shows that $X$ is
\emph{almost Fano} in the sense of \cite[Definition~3.1]{P03}.

Let $e_i$ be the $i$th unit vector in the $s$ coordinates, and
write $\sone=(1,\ldots,1)$. The preceding decomposition of $\C$
uses the rays generated by
\begin{equation}\label{eq:rays}
 \Rset=\{e_i,w_i:1\le i\le r\},\qquad w_i=\sone-2e_i .
\end{equation}
These are precisely the extremal rays. The equations
$s_j+s_l=0$ for $j,l\ne i$, $j\ne l$, cut out the ray of $e_i$
in $\C$, and $s_i+s_j=0$ for all $j\ne i$ cut out that of $w_i$.
For $v\in\VV$ and $u\in\R$, the transformation
\begin{equation}\label{eq:action}
 p_{ij}\longmapsto e^{u\ell_{ij}(v)}p_{ij}
\end{equation}
is induced by scaling column $i$ by $e^{u s_i(v)}$ for each $i$.
It fixes $P(\bp)$ and translates $y(\bp,w)$ by $uv$, by \eqref{eq:z}.
In Section~\ref{sec:direction} we realize the transformations for
$e_i$ and $w_i$ by varying only a few matrix entries.

\subsection{Norms of the boundary sections}
For $z\in U(\R)$ define
\[ \theta_{ir}(z)=\frac{R_i(z)}{R(z)},\qquad \theta_{ij}(z)=\frac{|z_i-z_j|}{R(z)}\prod_{b\ne i,j}\frac{R(z)}{R_b(z)} \quad(i,j\le m,\ i\ne j). \]
These are the reference norms of the canonical sections of the
$D_{ij}$. Indeed, dividing a difference by the exceptional sections
through which it factors gives the section of the strict transform.
Equivalently, for every lift above $z$ we have
$\theta_{ij}(z)=|p_{ij}|e^{-\ell_{ij}(\bh_0(\bp))}$. Set
$\varpi(z)=\min(1,\min_{i<j}\theta_{ij}(z))$. The norms are bounded
on $X(\R)$, as are the metric shifts. Hence
\begin{equation}\label{eq:minor}
 \varpi(z)e^{\ell_{ij}(y)}\ll |p_{ij}|\ll e^{\ell_{ij}(y)},\qquad
 \int_{U(\R)}\varpi(z)^{-\eta}\dd\tau_{\infty,H}(z)<\infty
 \quad(0<\eta<1).
\end{equation}
For the integral, bound $\varpi^{-\eta}$ by one plus the sum of the
$\theta_{ij}^{-\eta}$. Each divisor is smooth and reduced. Locally
along it the norm of its section is comparable to the absolute
value of one coordinate. Integrability follows in that coordinate,
even at intersections of several divisors.

In particular, the multiheights of $U(\Q)$ satisfy
$\Delta(\bh(P))\ge -C_0$ for a fixed $C_0>0$ by integrality of
the lifts. The region $\Delta(y)\ge-C_0$ is a translate of $\C$.
On it $\lambda$ is bounded below and $\|y\|\ll 1+|\lambda(y)|$.

\section{Positive clusters and the lattice bound}\label{sec:box}
\subsection{The polygon determined by a real point}
In \eqref{eq:measure} take $d>0$ and extend
the definitions by $x_2=d$ and $y_2=0$. For $2\le j\le r$ set
$\xi_j=|x_j|$ and $t_j=y_j/x_j$. The slopes are distinct, since
\begin{equation}\label{eq:slope}
 p_{ij}=\frac{x_i x_j}{d}(t_j-t_i)\qquad (2\le i,j\le r).
\end{equation}
By a \emph{chamber} we mean the region with prescribed signs of the
$x_j$ and a prescribed slope order $t_{i_1}<\cdots<t_{i_{k+1}}$.
Write $\pi=(1,i_1,\ldots,i_{k+1})$ for the corresponding polygon.
We keep the distinguished label attached to its column throughout.

For $e=\{i,j\}$ with $i<j$ write $p_e=p_{ij}$ and $c_e=|p_e|$. For any
cyclic order $\omega$ of the labels let $F_\omega$ be its sides and
define
\[ M_\omega(\bp)=\prod_{e\in F_\omega}c_e,\qquad M_*(\bp)=\min_\omega M_\omega(\bp). \]
The monomial $\prod_{e\in F_\omega}p_e$ on the sides has degree $-K_X$
\cite[Section~1.6]{FH}. Indeed, its $n+1$ sides avoiding the
distinguished label contribute $(n+1)L$. Each finite label occurs
twice around the polygon, so its exceptional class has coefficient
$2-(n+1)=1-n$.

\begin{proposition}[Positive fan coordinates]\label{prop:fan}
On a chamber with polygon $\pi$, the absolute values of the extended
fan cluster at $1$ are independent positive coordinates. They are
$\xi_j$ for $2\le j\le r$ and $q_h=|p_{i_h i_{h+1}}|$ for
$1\le h\le k$. For $1\le a<b\le k+1$ we have
\begin{equation}\label{eq:laurent}
 |p_{i_a i_b}|=\xi_{i_a}\xi_{i_b}
       \sum_{h=a}^{b-1}\frac{q_h}{\xi_{i_h}\xi_{i_{h+1}}}.
\end{equation}
Moreover $M_\pi(\bp)=M_*(\bp)$. For any triangulation of this polygon,
let $\Sigma$ consist of its diagonals and sides. Then
\begin{equation}\label{eq:clustermeasure}
 \dd\Om=M_\pi(\bp)\prod_{e\in\Sigma}\frac{\dd c_e}{c_e}.
\end{equation}
\end{proposition}

The expansion \eqref{eq:laurent} is the fan case of positivity for
polygon triangulations \cite[Theorem~1.2 and Corollary~1.7]{Sch}.
The product of logarithmic differentials in \eqref{eq:clustermeasure}
is the absolute cluster volume form \cite[Section~1.2.1]{GS}.
Fei and Hua compare the canonical form on the Grassmannian cone
with the form having ordinary differentials at the frozen variables
and logarithmic differentials at the mutable ones
\cite[proof of Proposition~2.3]{FH}. We compute the factor in
\eqref{eq:clustermeasure} to fix the normalization of
\eqref{eq:measure}.

\begin{proof}
Multiply each column $j\ge2$ by the sign of $x_j$, leaving the
first column fixed. By \eqref{eq:slope} the oriented minors read in
the order $\pi$ are now positive. We use this sign change only to
compute absolute values. The consecutive gaps are
\[ \gamma_h=t_{i_{h+1}}-t_{i_h}=\frac{d q_h}{\xi_{i_h}\xi_{i_{h+1}}}. \]
Given arbitrary positive $\xi_j,q_h$, recover $d=\xi_2$ and the
gaps, then the slopes by summing in both directions from $t_2=0$.
The prescribed signs recover $x_j$, and $y_j=x_jt_j$ gives the
remaining coordinates. Summing the gaps between $i_a$ and $i_b$
proves \eqref{eq:laurent}.

Choose a cyclic order attaining $M_*(\bp)$ and draw its edges on the
convex polygon $\pi$. By the positive exchange relation the product
on two crossing edges strictly exceeds the product on either
noncrossing pairing of their four vertices. One such pairing reconnects
the two paths left by deleting the crossing edges into a single
cycle, contradicting minimality. A cycle through all vertices with
no crossings uses only sides. Indeed a diagonal separates the other
vertices into two nonempty sets, and the rest of the cycle would
have to cross it to visit both. This proves $M_\pi=M_*$.

At fixed $x_j$ the change from the $k$ variable slopes to the
$k$ gaps has absolute determinant one, since $t_2=0$ is fixed.
The change from $\log\gamma_h$ to $\log q_h$ is a translation
at fixed $\xi_j$. Using $\dd x_j\dd y_j=\xi_j\dd\xi_j\dd t_j$
for $j\ge3$ in \eqref{eq:measure}, we obtain
\begin{align*}
 \dd\Om
 &=d^{2-k}\prod_{j=3}^r\xi_j^2\prod_{h=1}^k\gamma_h
    \prod_{j=2}^r\frac{\dd\xi_j}{\xi_j}
    \prod_{h=1}^k\frac{\dd q_h}{q_h},\\
 d^{2-k}\prod_{j=3}^r\xi_j^2\prod_{h=1}^k\gamma_h
 &=\xi_{i_1}\xi_{i_{k+1}}\prod_{h=1}^k q_h=M_\pi(\bp).
\end{align*}
This proves \eqref{eq:clustermeasure} for the fan.

Under a flip the product of the old and new diagonal coordinates
is a positive function of the unchanged coordinates. At fixed
values of these coordinates the logarithm of the new diagonal has
derivative $-1$ with respect to the logarithm of the old one. Thus
the absolute logarithmic volume is preserved. Every triangulation
can be made into the fan by flips. Until the fan is reached, a
triangle at $1$ has an opposite edge that is an interior diagonal.
Flipping this edge adds a diagonal through $1$. Since all sides
remain fixed, the result follows.
\end{proof}

\subsection{Dyadic boxes}
Assign each real array with $|p_{ij}|\ge1$ for $i<j$ to the first pair $i<j$ in lexicographic
order attaining the smallest $|p_{ij}|$. Call this pair $1,2$ in
that order. We count only arrays with $p_{12}>0$. Each point then
contributes exactly $2^{r-1}$ lifts by Lemma~\ref{lem:lift}.
The map $\bp\mapsto-\bp$ preserves $P(\bp)$ and $y(\bp,w)$.
For conditions on these two quantities and the absolute minors,
our sign convention therefore also selects half the real volume.

Partition the absolute values of all minors
into half-open dyadic intervals $[P,2P)$, $P$ a power of two at least
one. A \emph{box} $\B$ is the part of the resulting region on
the cone with a specified minimizing pair and $d>0$. Ignore empty
boxes. Write $P_{ij}=P_{ji}$ for the lower end of the interval of
$|p_{ij}|$. Set $D=P_{12}$, $X_j=P_{1j}$ for $j\ge2$, and
$Y_j=P_{2j}$ for $j\ge3$. Thus $X_2=D$ and $X_j,Y_j\ge D$
for $j\ge3$. We impose the height and local conditions separately.

Let $\B^+$ be the region on the real cone with $d>0$ obtained by
enlarging all intervals $[P,2P)$ to $[P/2,4P]$ and dropping the
minimizing pair condition. The enlarged boxes have bounded overlap,
since there are only finitely many possible pairs. On $\B^+$
each $\log|p_{ij}|$ varies by at most $\log 8$. By \eqref{eq:z}
each $\log|Z_i-Z_j|$ therefore varies by $O_n(1)$, and so does
each coordinate of $\bh_0(\bp)$. Hence $y(\bp,w)$ varies by $O(1)$
on $\B^+\times\X(\Zhat)$.

\subsection{Inserting one vertex at a time}
Let $N(\B)$ count admissible integral arrays in $\B$. The following
bound holds even if $\Om(\B)=0$.

\begin{proposition}\label{prop:comparison}
For every $\bp\in\B$ we have
\[ N(\B)\ll M_*(\bp)\asymp\Om(\B^+). \]
\end{proposition}
\begin{proof}
Fix a real array $\bp\in\B$ and any cyclic order $\omega$.
Write $c_{ij}=|p_{ij}|$ and $\xi_i=c_{1i}$, so $\xi_1=0$.
All these numbers refer to the fixed array. We count the integral
matrices of Lemma~\ref{lem:matrix} in the same box.

There are $O(D^2)$ choices for the first two columns together.
Start with the cycle on $1,2$, counting its side twice, so its
product is $c_{12}^2\asymp D^2$. Insert $j\ge3$ in order of
increasing $X_j$, breaking ties by index. At each stage use the
cyclic order induced by $\omega$ on the labels already inserted.

When $j$ is inserted between $l$ and $h$, the product of the sides
is multiplied by $c_{lj}c_{jh}/c_{lh}$. Let $m_j$ count the choices
for the new column with the preceding columns fixed. We will show
that $m_j\ll c_{lj}c_{jh}/c_{lh}$.
The Pl\"ucker relation gives
\[ \xi_j c_{lh}\le \xi_l c_{jh}+\xi_h c_{lj}. \]
This holds also if one neighbour is $1$. Interchange the names of
the neighbours if necessary so that $\xi_l c_{jh}\ge\xi_j c_{lh}/2$.
Then $l\ne1$ and $X_l\le X_j$.

There are $O(P_{lj})$ possible values of $\det(v_l,v_j)$.
For each value the integral solutions form a translate of $\Z v_l$,
since $v_l$ is primitive. Their second coordinates are spaced by $|x_l|\ge X_l$, so $|x_j|<2X_j$ leaves
$O(X_j/X_l)$ choices. Thus
\[ m_j\ll P_{lj}\frac{X_j}{X_l}\ll c_{lj}\frac{\xi_j}{\xi_l}\le 2\frac{c_{lj}c_{jh}}{c_{lh}}. \]
Multiplying over the insertions gives $N(\B)\ll M_\omega(\bp)$.
Taking the minimum proves the first bound.

For the volume comparison take the polygon $\pi$ determined by
the slopes of $\bp$. By Proposition~\ref{prop:fan} we can vary the logarithm
of every fan coordinate in this chamber independently by at most $\eps=(\log 2)/6$. Each term in
\eqref{eq:laurent} contains at most five factors, counting reciprocals.
By positivity every absolute minor changes by a factor between
$e^{-5\eps}$ and $e^{5\eps}$. Thus the whole logarithmic cube lies
in $\B^+$. It has fixed positive logarithmic volume, and $M_\pi$
on it is comparable to $M_*(\bp)$. By \eqref{eq:clustermeasure}
we have $\Om(\B^+)\gg M_*(\bp)$.

Conversely, on each chamber meeting $\B^+$ the logarithm of every
coordinate of its own fan ranges over an interval of length at most
$\log 8$. At each $\bp'\in\B^+$ the density in these logarithmic
coordinates is $M_*(\bp')\le M_\pi(\bp')\ll M_\pi(\bp)=M_*(\bp)$.
Summing over the bounded number of chambers gives the reverse
inequality.
\end{proof}

\subsection{Uniform bounds for translated sets}
Fix a bounded set $K_0\subset\VV$. Write $\mathfrak B(\vt)$ for
the boxes $\B$ for which some $\bp\in\B$ and $w\in\X(\Zhat)$
satisfy $y(\bp,w)\in\vt+K_0$. We write $\varpi(\bp)=\varpi(P(\bp))$.

\begin{corollary}\label{cor:tail}
For $0<\eta<1$ we have
\begin{equation}\label{eq:weighted}
 \sum_{\B\in\mathfrak B(\vt)}\int_{\B^+}\varpi(\bp)^{-\eta}\dd\Om(\bp)
 \ll_{K_0,\eta} e^{\lambda(\vt)} .
\end{equation}
For every $0<b\le1$ it follows that
\[ \#\{P\in U(\Q):\bh(P)\in\vt+K_0,\ \varpi(P)\le b\} \ll_{K_0,\eta} b^\eta e^{\lambda(\vt)} . \]
\end{corollary}
\begin{proof}
On $\B^+\times\X(\Zhat)$ the vector $y-\vt$ lies in a fixed
ball, by the bounded variation of its coordinates. Integrate also
over $\X(\Zhat)$, whose reference measure has positive finite mass.
Bounded overlap, \eqref{eq:jac} and \eqref{eq:minor} now give
\eqref{eq:weighted}. For the count we need only boxes containing
a lift with $\varpi(\bp)\le b$. On the whole enlargement we then have
$\varpi\ll b$, since each $\theta_{ij}$ varies by a bounded factor
there. Apply Proposition~\ref{prop:comparison} and \eqref{eq:weighted}.
\end{proof}

\section{Counting in the plane lattices}\label{sec:sieve}
In a box $\B$ set
\[ A_j=X_jY_j/D,\qquad H_j=\max(X_j,Y_j),\qquad V=D^2\prod_{j=3}^r A_j,\qquad F=\sqrt D. \]
We have $A_j\ge H_j\ge D$. For fixed $d,a$, each column
$v_j=(u_j,x_j)$ has $O(A_j)$ choices, since there are $O(X_j)$
choices for $x_j$ and then $O(Y_j/d)$ for $y_j=ax_j-du_j$.
Thus $V$ bounds both the number of tuples of matrix entries and
$\Om(\B)$ up to constant factors. It can be much larger than
$\Om(\B^+)$ when several slopes are close. We apply the local
tests to tuples of matrix entries. Lemma~\ref{lem:matrix} identifies
the surviving tuples with admissible arrays.

\subsection{Averaging the shortest vector}
For $0\le a<d$ let $s(a,d)$ be the length of a shortest nonzero
vector of $\Lambda_{a,d}$. We will use
\begin{equation}\label{eq:short}
 s(a,d)\ll\sqrt d,\qquad
 \sum_{0\le a<d}\frac1{s(a,d)}\ll\sqrt d .
\end{equation}
For the first bound, the square $[0,\lfloor\sqrt d\rfloor]^2$
contains more than $d$ integer points, so two lie in one lattice coset.
For $1\le U\le\sqrt d$ there are $O(U^2)$ choices of $a$ with
$s(a,d)<U$. A shorter vector has $0<|x|<U$, $|y|<U$, since
$x=0$ would imply $d\mid y$. For fixed $x$ write $g=\gcd(x,d)$.
There are $O(U/g)$ possible multiples $y$ of $g$, each giving
$g$ solutions for $a$ modulo $d$. Summing over dyadic ranges of
$s(a,d)$ proves the second bound.

We use sets $\mathcal E\subset\B$ cut out by a fixed semialgebraic
family in $d,x_j,y_j$. Thus the number and degrees of polynomials
in a description by sign conditions are bounded, with arbitrary
real coefficients. The box conditions have this property by
\eqref{eq:lattice}. Every affine line meets such a set in a bounded
number of intervals and points, by counting roots on the line.
Consequently a progression of step $h$ meets a section of length
$L$ in $L/h+O(1)$ points.

\begin{lemma}\label{lem:grid}
For a residue class $\mathbf c$ of the $2m$ entries $d,a,u_j,x_j$
modulo $b$, let $N_{\mathbf c}(\mathcal E)$ count tuples in that
class with $0\le a<d$ and minors in $\mathcal E$. For $1\le b\le F$,
\begin{equation}\label{eq:grid}
 \sum_{\mathbf c\bmod b}\sup_{\mathcal E}
 \big|N_{\mathbf c}(\mathcal E)-b^{-2m}\Om(\mathcal E)\big|
 \ll Vb/F .
\end{equation}
\end{lemma}

\begin{proof}
Fix $d,a$ and write $s=s(a,d)$. First suppose $b\le s$.
The prescribed class of $(u_j,x_j)$ gives a translate of
$b\Lambda_{a,d}$ in the $(x_j,y_j)$-plane. A shortest vector is
primitive in the lattice and extends to a basis. Lines parallel to
it through points of the translate have spacing $bd/s$, and on
each line the points have spacing $bs$.

We give the planar estimate explicitly to account for the offsets
along the lines. For a general result on lattice counting see \cite[Theorem~1.3]{BW}.
Take orthonormal coordinates $t,z$ parallel and perpendicular
to the shortest vector. Let $I(t,z)$ be the indicator of a section.
Its diameter is $O(H_j)$, so $O(1+H_js/(bd))$ lines
can meet it. On each line the interval estimate removes the offset
with error $O(1)$. The remaining main term is
\[ \frac1{bs}\int_{\R}\sum_{z\in z_0+(bd/s)\Z}I(t,z)\dd t. \]
At fixed $t$ the same estimate replaces the inner sum by
$(s/(bd))\int I(t,z)\dd z$ up to $O(1)$. This gives the area
divided by $db^2$ with total error
\[ O\left(1+\frac{H_js}{bd}+\frac{H_j}{bs}\right) \ll \frac{A_j}{b^2}\frac b s . \]
Indeed $s^2\ll d$, $bs\ll D$ and $H_j\le A_j$. By the same
estimate the whole rectangle contributes $O(A_j/b^2)$, whether
counted or integrated with the lattice density. Apply the estimate
successively to all columns, passing each sum inside the preceding
integrals. Writing $I_{\mathcal E}(d)$ for the volume of the section
in the $x_j,y_j$ at $d$, we obtain
\[ \frac{I_{\mathcal E}(d)}{d^k b^{2k}} +O\left(\frac b s\prod_{j=3}^r\frac{A_j}{b^2}\right). \]

After summing absolute errors over the $b^{2k}$ classes of the
last $k$ columns, the bound $O((b/s)\prod_j A_j)$ holds also
when $s<b$. Indeed the total count and total comparison volume are
each $O(\prod_j A_j)$ even if the sets vary with the class. For
the count each tuple still occurs at most once. Thus summing over
$d,a$ costs $O(Vb/F)$ by \eqref{eq:short}. Summing over residues before averaging over $a$ allows us to reach
$b=\sqrt D$.

It remains to sum the volume terms. For fixed $\mathbf c$ there
are $d/b+O(1)$ values of $a$ in its class. Up to an error
$O(b^{-2m}Vb/D)$ we thus obtain
\[ b^{-2k-1}\sum_{\substack{D\le d<2D\\d\equiv c_d\bmod b}}
       d^{1-k} I_{\mathcal E}(d), \]
where $c_d$ is the prescribed residue. For fixed $x_j,y_j$, the
interval estimate and partial summation with weight $d^{1-k}$
replace the sum by the integral divided by $b$, up to $O(D^{1-k})$.
Integrating the error in $x_j,y_j$ and including the prefactor
costs $O(b^{-2m}Vb/D)$ since $V=D^{2-k}\prod_{j\ge3}X_jY_j$.
The integral has density \eqref{eq:measure}. Summing over $\mathbf c$
proves \eqref{eq:grid}.
\end{proof}

\subsection{Large primes}
Let $K_0$ be a bounded centrally symmetric convex neighbourhood
of the origin in $\R^2$. For any sublattice of index $h$, the
number of its vectors in $K_0$ that are primitive in $\Z^2$ is
\begin{equation}\label{eq:triangle}
 O\bigl(1+\operatorname{area}(K_0)/h\bigr).
\end{equation}
Indeed, choose one vector from each opposite pair in a half-plane
and order them by angle. No two are proportional. Consecutive
vectors span triangles with the origin of area at least $h/2$.
These triangles have disjoint interiors and lie in $K_0$.

\begin{lemma}\label{lem:tail}
For $1\le Y\le F$ the number of tuples in $\B$ admissible at
all primes up to $Y$ but failing at some prime $\ell>Y$ is $O(V/Y)$.
\end{lemma}
\begin{proof}
First exclude nonprimitive columns. If $\ell\mid a,d$ with
$\ell>Y$, there are $O(D^2/\ell^2)$ choices for the pair, since
$\ell\le d<2D$. Their total contribution is $O(V/Y)$.
For $j\ge3$ the column $v_j$ belongs to the parallelogram
\[ K_j=\{(u,x):|x|\le2X_j,\ |ax-du|\le2Y_j\},\qquad \operatorname{area}(K_j)=16X_jY_j/d. \]
If $g=\gcd(u_j,x_j)>1$, then $g>Y$ by the small prime tests.
The vector $(x_j,y_j)/g$ is nonzero in $\Lambda_{a,d}$, so
$g\ll H_j/s(a,d)$. Apply \eqref{eq:triangle} in $K_j/g$ to the
primitive vector $v_j/g$. The number of excluded columns is
\[ \ll\sum_{Y<g\ll H_j/s(a,d)}(1+A_j/g^2) \ll H_j/s(a,d)+A_j/Y . \]
Averaging over $a$ gives $O(A_j/Y)$ by \eqref{eq:short}, since
$Y\le F$ and $H_j\le A_j$. This suffices after summing over the
other columns and $d$.

All columns now remain nonzero modulo every prime. Failure of
admissibility implies that some three directions coincide, including
in the rank one case. We need only this implication. Given a fixed
primitive column, coincidence with it modulo $\ell$ requires a
second column to lie in a lattice of index $\ell$. Thus for a free
column $j\ge3$ there are $O(1+A_j/\ell)$ choices by
\eqref{eq:triangle}.

Set $A_1=A_2=D$ and order the three indices $h,l,j$ by increasing
$A_i$, breaking ties by index. Thus $j\ge3$. For $Y<\ell\le A_l$
and $l\ge3$, fix $v_h$ and apply the last bound independently to
$v_l,v_j$. This gives $O(V/\ell^2)$ tuples. If $(h,l)=(1,2)$,
coincidence requires $\ell\mid d$, leaving $O(D^2/\ell)$ choices
for $d,a$. The bound on $v_j$ again gives $O(V/\ell^2)$.

For $\ell>A_l$, fix all columns except $v_j$. The integer
$\det(v_h,v_l)$ is nonzero in $\B$ and has absolute value
$O(A_l^2)$ by \eqref{eq:lattice} and the ordering. It has only
$O(1)$ prime divisors larger than $A_l$, also when $A_l=1$.
For each of them the free column has $O(A_j/A_l)$ possibilities.
The resulting bound $O(V/A_l)$ suffices since $A_l\ge F$.
Summing over triples proves the lemma.
\end{proof}

\subsection{A sieve for varying real conditions}
We give the sieve in a form that also applies when some matrix entries
are fixed. Let $\mathscr U\subset\R^h$ contain $O(V)$ integer tuples
and have volume $O(V)$. Let $\mathscr E$ be a family of measurable
subsets of $\mathscr U$. We assume the discrepancy bound
\begin{equation}\label{eq:discrepancy}
 \sum_{\mathbf c\bmod b}\sup_{E\in\mathscr E}
 \left|\#(E\cap(\mathbf c+b\Z^h))-b^{-h}\operatorname{vol}(E)\right|
 \ll Vb/F\qquad(1\le b\le F).
\end{equation}
At each prime $\ell$ exclude a set of residue classes of proportion
$\gamma_\ell$. For squarefree $b$ set
$\gamma(b)=\prod_{\ell\mid b}\gamma_\ell$. Assume that for some $M\ge1$
\begin{equation}\label{eq:sievemoment}
 \sum_{b\ \mathrm{squarefree}}\sqrt b\,\gamma(b)\le M
\end{equation}
and that for $1\le Y\le F$ at most $O(MV/Y)$ tuples pass all tests
up to $Y$ but fail at a larger prime.

\begin{lemma}\label{lem:sieve}
For each class $\mathbf c\bmod Q$ choose a function $f_{\mathbf c}$
on $\mathscr U$ which is constant of absolute value at most one
on each of at most $J$ disjoint members of $\mathscr E$, and zero
elsewhere. Take $f_{\mathbf c}=0$ for classes failing at any prime
dividing $Q$. For $J,Q\ge1$ we have
\[
 \sum_{\mathbf u\in\mathscr U\cap\Z^h}^{*} f_{\mathbf u\bmod Q}(\mathbf u)
 =\prod_{\ell\nmid Q}(1-\gamma_\ell)\,
       Q^{-h}\sum_{\mathbf c\bmod Q}\int_{\mathscr U} f_{\mathbf c}
   +O\left(MV\min\{1,(JQ/F)^{1/10}\}\right),
\]
where the star restricts the sum to tuples passing every test.
\end{lemma}
\begin{proof}
Denote the average of the integrals by $I_Q$. The result is
immediate if $JQ\ge F$. Otherwise set $Y=(F/(JQ))^{1/5}$.
For each prime $\ell\nmid Q$ let $\chi_\ell$ indicate failure at
$\ell$ and write $\chi_b=\prod_{\ell\mid b}\chi_\ell$ for squarefree
$b$ prime to $Q$. All sums over $b$ below have these restrictions.
For $b\le Y^2$ the sum over all tuples with weight
$f_{\mathbf u\bmod Q}(\mathbf u)\chi_b(\mathbf u)$ equals
$\gamma(b)I_Q+O(VJQb/F)$. Indeed the Chinese remainder theorem gives the main term, and
\eqref{eq:discrepancy} applies $J$ times at modulus $Qb\le F$.

Expand $\prod_{\ell\le Y,\,\ell\nmid Q}(1-\chi_\ell)$ in increasing
prime order. Stop expanding a term when the product of its selected
primes first exceeds $Y$. This product is at most $Y^2$ and
determines the term uniquely. Since the remaining factors lie
in $[0,1]$, the M\"obius function $\mu$ gives
\[ \left|\prod_{\substack{\ell\le Y\\\ell\nmid Q}}(1-\chi_\ell)
     -\sum_{b\le Y}\mu(b)\chi_b\right|\le\sum_{Y<b\le Y^2}\chi_b. \]
Apply the preceding estimate to the truncated sum, and use it with
$|f_{\mathbf c}|$ on the right. After completing the Euler product
and accounting for larger primes, the total error is
\[ \ll V\left(\sum_{b>Y}\gamma(b)+\frac{JQ}{F}\sum_{b\le Y^2} b+ \frac{M}{Y}\right) \ll V\left(MY^{-1/2}+\frac{JQY^4}F\right)\ll MVY^{-1/2}.\qedhere \]
\end{proof}

\begin{corollary}\label{cor:sieve}
For $w\in\X(\Zhat)$ let $\mathcal E_w\subset\B$ depend only on $w$
modulo $Q$. Suppose each $\mathcal E_w$ is a disjoint union of at
most $J$ sets as in Lemma~\ref{lem:grid}. Let $N_\mathcal E$ count
admissible integral arrays $\bp\in\mathcal E_w$, using the finite
adelic image $w$ of $P(\bp)$. Then
\[ N_\mathcal E=\int_{\X(\Zhat)}\Om(\mathcal E_w)\dd\tau_{\fin,0}(w) +O\left(V\min\{1,(JQ/F)^{1/10}\}\right). \]
\end{corollary}
\begin{proof}
Take $\mathscr U$ to be the region of real tuples $d,a,u_j,x_j$
above $\B$ with $0\le a<d$. The map to minors sends its volume
to $\Om$ since the changes $u_j\mapsto y_j$ give a factor $d^{-k}$
and integration in $a$ gives $d$. Thus \eqref{eq:grid} is
\eqref{eq:discrepancy} for the inverse images of our family.
By Lemma~\ref{lem:local} we have $\gamma_\ell=1-\sigma_\ell\ll\ell^{-2}$,
so \eqref{eq:sievemoment} holds with $M\ll1$ by an Euler product.
Lemma~\ref{lem:tail} gives the large prime bound. Use the test
$\mathcal E_w$ in every admissible class at $Q$. Lemma~\ref{lem:local}
identifies the average of the volumes times
$\prod_{\ell\nmid Q}\sigma_\ell$ with the stated integral.
Lemma~\ref{lem:matrix} gives uniqueness of the tuple after sieving.
\end{proof}

\section{Counting by multiheight}\label{sec:multi}
We first prove Theorem~B for boxes $K$ in the coordinates dual
to $L,E_1,\ldots,E_m$. We allow open, closed or half-open intervals
with endpoints in a fixed bounded range. Fix
$\test=\test_\infty\times[C]_q$ as in the introduction and write
$\Delta=\Delta(\vt)$, $T=\lambda(\vt)$. For the quantitative estimate
it suffices to treat $0<\epsilon=q e^{-\Delta/2}<1$, since Corollary~\ref{cor:tail} bounds the count on $U$ by $O(e^T)$
for every $\vt$.

\subsection{Approximating the metric}
Compose a projective embedding of $X$ with the map
$[v]\mapsto vv^{\mathsf t}/(v^{\mathsf t}v)$ and rescale its entries
to lie in $[0,1]^N$. Use the maximum distance in this smooth
semialgebraic embedding of $X(\R)$. On $X(\Q_\ell)$ give distinct
points distance $\ell^{-e}$, where $e$ is the largest integer
for which they agree modulo $\ell^e$, allowing $e=0$.
These distances are locally comparable with coordinate distances.
At the primes, integral \'etale coordinates preserve congruences
within a residue class modulo $\ell$.
Let $S$ be the finite set of primes with $b_\ell\ne0$. Let
$\omega(t)$ be the sum over $S\cup\{\infty\}$ of the maximum
oscillations of the vector functions $b_v$ on pairs at distance
at most $t$, using the maximum norm on $\VV$ in our dual basis. Then $\omega(t)\to0$
as $t\to0$. For H\"older metrics, $\omega(t)\ll t^\beta$ for some
$\beta>0$.

Use a mesh $0<h\le1$ and partition $X(\R)$ into $J\ll h^{-N}$
cells using cubes of side $h$, assigning their faces disjointly.
At $\ell\in S$ take the least $e_\ell\ge0$ with $\ell^{-e_\ell}\le h$.
We work modulo
\begin{equation}\label{eq:mesh}
 Q=q\prod_{\ell\in S}\ell^{e_\ell}\ll q h^{-\#S}.
\end{equation}
Replace $b_\infty$ on each real cell, and $b_\ell$ on each
class modulo $\ell^{e_\ell}$ for $\ell\in S$, by one of its
values there. Denote
the resulting approximation to $y(\bp,w)$ by $\widehat y(\bp,w)$.
Its error in the maximum norm is at most $\omega(h)$.

\subsection{The estimate for boxes}
\begin{proposition}\label{prop:window}
For H\"older metrics and some $\delta_0>0$, uniformly in $q,C$
and the endpoints of $K$, we have
\begin{equation}\label{eq:window}
 e^{-T}\#\{P\in U(\Q)\cap\test:\bh(P)-\vt\in K\}
  =\nu(K)\tau_H(\test)+O\bigl(\min(1,q e^{-\Delta/2})^{\delta_0}\bigr).
\end{equation}
For continuous metrics and fixed $q$ the error is $o(1)$ as
$\Delta\to\infty$.
\end{proposition}
\begin{proof}
Take $h=\epsilon^{1/(2(N+\#S+1))}$. Shrink and enlarge $K$ by
moving its faces by $2\omega(h)$, allowing an empty inner box.
Testing $\widehat y-\vt$ in the two boxes gives lower and upper
bounds for the desired count. When $\omega(h)=0$ use $K$ itself.
In each cell and residue class, the resulting conditions in a
dyadic box $\B$ are semialgebraic with bounded complexity. Indeed,
after exponentiation the height conditions are bounds on $R(Z)$
and $|a_i|R(Z)/R_i(Z)$. All thresholds are parameters. The cell
and the real condition on $P(\bp)$ also have bounded complexity.

Apply Corollary~\ref{cor:sieve} to each test in $\B$. The absolute
error is at most a constant times
\[ \min\{\Om(\B^+),\,V(JQ/F)^{1/10}\}, \]
using Proposition~\ref{prop:comparison} for the first bound.
Only boxes in $\mathfrak B(\vt)$ for a fixed larger $K_0$ occur.
At every $\bp\in\B^+$ we have
\[ D\gg\varpi(\bp)e^\Delta,\qquad V\asymp |p_{12}|^{2-k}\prod_{j=3}^r|p_{1j}p_{2j}| \ll \varpi(\bp)^{-(k-2)}e^T,\qquad M_*(\bp)\gg\varpi(\bp)^r e^T . \]
Indeed $y-\vt$ is bounded, and both the monomial for $V$ and every
side product have total exponent two at each label. Thus the
exponential in \eqref{eq:minor} contributes $e^{\lambda(y)}$ to
each. Since $M_*(\bp)\asymp\Om(\B^+)$ throughout the enlargement,
we get $V\ll\varpi(\bp)^{-2k}\Om(\B^+)$. Also
$JQ/F\ll\epsilon^{1/2}\varpi(\bp)^{-1/2}$ by \eqref{eq:mesh} and
$F=\sqrt D$. Taking the geometric mean of the two error bounds
with weight $1/(5k)$ on the second, and averaging over $\bp\in\B^+$,
bounds the error by
\[ \ll \epsilon^{1/(100k)}\int_{\B^+}\varpi(\bp)^{-1/2}\dd\Om(\bp). \]
By \eqref{eq:weighted} the sum is $O(\epsilon^{1/(100k)}e^T)$.

Divide the counts by $2^{r-1}$ and restore the other sign in the
volumes. Thus the comparison measure is $2^{-r}\Pi$, restricted
to $|p_{ij}|\ge1$. Without this restriction, \eqref{eq:jac} gives
exactly $e^T\nu(K)\tau_H(\test)$ for the original test on $y$.
Moving the faces and approximating $y$ costs $O(e^T\omega(h))$
by the same identity, since only strips of that width occur.
In the enlarged window a minor of absolute value less than one
requires $\varpi\ll e^{-\Delta}$ by \eqref{eq:minor}. Its volume
is $O(e^{T-\Delta/2})$ by the integral there with $\eta=1/2$.
The claimed estimates follow.
\end{proof}

\begin{proof}[Proof of Theorem~B]
As observed in the introduction, $U$ may be replaced by $X$ for
large $\Delta$. Proposition~\ref{prop:window} handles coordinate
boxes. For a polytope $K$, approximate it from inside and outside by
unions of boxes of side
$h=\epsilon^{\delta_0/(r+1)}$ when $\epsilon<1$. There are
$O_K(h^{-r})$ boxes, and those meeting a face have total $\nu$-mass
$O_K(h)$. Summing \eqref{eq:window} gives the stated estimate,
also for irrational face normals.

For continuous metrics the box limits yield weak convergence of
the scaled counting measures of $(\bh(P)-\vt,P)$ on any fixed
closed box times $X(\Ah_\Q)$ to the restriction of
$\nu\otimes\tau_H$. Indeed their masses are bounded, and step
functions on products of boxes, real cells and residue classes
approximate continuous functions uniformly. Take a box containing
$\overline K$ in its interior. The boundary of $K\times\test$ has
zero limiting measure, proving the general assertion.
\end{proof}

For example, on $X_3^5$ with the reference metrics choose
$\vt$ with all $s_i=(\log M)/2$. Then $\Delta(\vt)=\log M$,
$\vt(L)=4\log M$ and $\vt(E_i)=\log M$. Theorem~B counts
points in $U(\Q)$ with
\[ M^4\le R(z)\le 2M^4,\qquad M\le g_i(z)R(z)/R_i(z)\le 2M\quad(1\le i\le5). \]
For $K=[0,\log 2]^6$ the integral of $e^{\lambda(y)}$ separates
in the dual basis. Thus the count is
$\frac{15}{4}(\frac38)^5\tau_{H_0}(X(\Ah_\Q))M^6+O(M^{6-\delta})$.
Here all fifteen divisor classes take the same value on $\vt$.

\section{A directional estimate near the boundary}\label{sec:direction}
Assume from now through Section~\ref{sec:zeta} that the metrics
are H\"older, unless stated otherwise. Keep the local condition
$\test=\test_\infty\times[C]_q$. To remove the exponential density
from \eqref{eq:window} consider the measure on $\VV$
\[ \dd\mu_{\test}(y)=\sum_{P\in U(\Q)\cap\test} H(P)^{-1}\dd\delta_{\bh(P)}(y), \]
where $\delta_x$ is unit mass at $x$. Its mass on every translate
of a fixed bounded set is $O(1)$ by Corollary~\ref{cor:tail}.
For $g$ of class $C^1$ supported in a fixed ball we have
\begin{equation}\label{eq:smooth}
 \int g(y-\vt)\dd\mu_{\test}(y)
 =\tau_H(\test)\int g(u)\dd u
    +O\bigl(\|g\|_{C^1}\min(1,q e^{-\Delta(\vt)/2})^{\delta_1}\bigr)
\end{equation}
with $\delta_1=\delta_0/(r+1)$, taking $\delta_0\le1$ in
\eqref{eq:window}. Indeed, approximate $e^{-\lambda(u)}g(u)$ by
constants on a grid of mesh $h=\min(1,q e^{-\Delta(\vt)/2})^{\delta_1}$.
The approximation costs $O(h\|g\|_{C^1})$ by the local mass bound.
Summing \eqref{eq:window} over $O(h^{-r})$ boxes costs the same.

Near the boundary $\Delta(\vt)$ may stay bounded as $\lambda(\vt)$
grows. We still obtain cancellation along one of the rays in \eqref{eq:rays}.

\begin{samepage}
\begin{proposition}\label{prop:direction}
Fix a closed ball $K_0\subset\VV$ about zero. For each $\vt\in\VV$
there exists $v\in\Rset$ such that, with $T=\lambda(\vt)$,
\begin{equation}\label{eq:direction}
 \left|\int_{\VV} (\partial_v\psi)(y-\vt)\dd\mu_{\test}(y)\right|
 \ll q e^{-cT}\|\psi\|_{C^2}
\end{equation}
for all smooth $\psi$ supported in $K_0$. Here $\partial_v$ is the
directional derivative, $c>0$ is fixed, and the bound is uniform
in $q,C$ and $\vt$.
\end{proposition}
\end{samepage}

\subsection{Which entries can vary?}
The local mass bound proves \eqref{eq:direction} for bounded $T$,
and outside a fixed translate of $\C$ the integral is zero.
We may therefore assume $T$ large and $\Delta=\Delta(\vt)\ge-O(1)$. Write $s_i=s_i(\vt)$ and order the labels so that
$s_1\le\cdots\le s_r$, moving the distinguished label with them.
Let $\sigma=1/(4r)$, so $s_r\ge2\sigma T$. If $\Delta\ge\sigma T/4$,
use \eqref{eq:smooth} with $g=\partial_v\psi$ for any $v\in\Rset$.
The main term vanishes since $\psi$ has compact support, and the
error is $O(q e^{-\delta_1\sigma T/8}\|\psi\|_{C^2})$.

Suppose henceforth that $\Delta=s_1+s_2<\sigma T/4$. We use the
pair $1,2$ chosen by the order of the $s_i$ alone. We use all $2^{r-1}$ lifts of each point with $d=p_{12}>0$.
In particular $d$ need no longer be a smallest minor. For a small fixed $\eps>0$
restrict to
\begin{equation}\label{eq:cut}
 \varpi(P)\ge e^{-\eps T}.
\end{equation}
By Corollary~\ref{cor:tail} this costs
$O(e^{-\eps T/2}\|\psi\|_{C^2})$ in \eqref{eq:direction}.

For this section take $X_j=e^{s_1+s_j}$, $Y_j=e^{s_2+s_j}$ for
$j\ge3$. By \eqref{eq:minor} all relevant lifts satisfy
\begin{equation}\label{eq:outer}
 C_1^{-1}e^{\Delta-\eps T}\le d\le C_1 e^\Delta,\qquad
 |x_j|\le C_1 X_j,\qquad |y_j|\le C_1 Y_j
\end{equation}
for a fixed $C_1$. Choose it large enough that the bounds hold
also for real lifts satisfying \eqref{eq:cut} with any bounded
metric shifts used in Section~\ref{sec:multi} and $y-\vt$ in a
fixed enlargement of $K_0$ containing $K_0+[-1,1]v$ for every
$v\in\Rset$. In these ranges $\log(1+|p_{ij}|)\ll T$ for $d\ge1$ by
\eqref{eq:lattice} and $\|\vt\|\ll T$.

Fix the integers $d,a$ with $0\le a<d$. In the following two
cases let $F_0=e^{\sigma T/2}$. We specify the other entries to fix
and the volume bound $V_0$ for the free entries.
\begin{enumerate}
\item If $s_1+s_r\ge\sigma T$, choose $v=e_r$ and fix all columns
except $v_r=(u_r,x_r)$. The free entries range over the
parallelogram in \eqref{eq:outer}, with
\[ V_0=X_rY_r/d,\qquad X_r,\ Y_r/d\gg F_0 . \]
Indeed $Y_r\ge X_r$ and $d\ll e^{\sigma T/4}$.
Multiplication of this column by $e^z$ induces \eqref{eq:action}
with parameter $z$. The Jacobian is $e^{2z}=e^{z\lambda(v)}$.

\item If $s_1+s_r<\sigma T$, we have $s_1<-\sigma T$ and
$s_j\ge\sigma T-O(1)$ for $j\ge2$. Choose $v=w_1$ and fix all
$x_j$. Vary $u_3,\ldots,u_r$, or equivalently $y_j=ax_j-du_j$.
Here
\[ V_0=\prod_{j=3}^r(Y_j/d),\qquad Y_j/d\gg e^{s_j-s_1}\gg F_0 . \]
Replacing each $y_j$ by $e^{2z}y_j$ fixes the minors incident to
$1$ and multiplies all others by $e^{2z}$ by \eqref{eq:lattice}.
This is \eqref{eq:action} for $w_1$. In the $u_j$ coordinates
its Jacobian is $e^{2kz}=e^{z\lambda(v)}$.
\end{enumerate}

For each \emph{fibre} of the projection to the fixed entries,
$V_0$ bounds both the count and volume in the free entries up to
a constant. In both cases
we have
\begin{equation}\label{eq:fibres}
 \sum_{\text{fibres}}V_0\ll e^{T+k\eps T}.
\end{equation}
Indeed $X_j\gg1$ and $Y_j/d\gg1$, so each fixed column has
$O(X_jY_j/d)$ choices, or $O(X_j)$ if only $x_j$ is fixed.
There are $O(e^{2\Delta})$ choices for $d,a$.

To obtain \eqref{eq:fibres}, combine the lower bound on $d$ in
\eqref{eq:outer} with
\[ e^{2\Delta}\prod_{j=3}^r (X_jY_j e^{-\Delta})=e^T. \]

\subsection{The sieve on a fibre}
Ignore fibres with no admissible integer completion in
\eqref{eq:outer} having all off-diagonal minors nonzero. They
contribute nothing to the sum. On each remaining fibre let
$\mathscr U$ consist of the real free entries satisfying
\eqref{eq:outer} with those minors nonzero.

\begin{lemma}\label{lem:fibre}
On each such fibre the hypotheses of Lemma~\ref{lem:sieve} hold
for admissibility with $V=V_0$, $F=F_0$ and $M=\exp(O(\sqrt T))$.
We may use any semialgebraic family of bounded complexity on the
free entries, uniformly in the fixed entries.
\end{lemma}
\begin{proof}
In case (1) write $L=X_r$ and $L'=Y_r/d$. The parallelogram
has $|x_r|\ll L$ and $|u_r-(a/d)x_r|\ll L'$. At fixed $x_r$
there are $O(L')$ choices for $u_r$, so both count and volume
are $O(LL')$. For a class modulo $b\le F_0$, apply the interval
estimate first in $u_r$ at a cost $O(L/b)$. In the resulting
integral sum over $x_r$ at fixed $u_r$. Since $0\le a/d<1$,
the projection to $u_r$ has length $O(L+L')$. The second error
is therefore $O((L+L')/b)$, including the factor $1/b$ from
the first integration. Both errors are $O(V_0/(b F_0))$.

In case (2) use the enclosing intervals of lengths $O(Y_j/d)$.
All scales $Y_j/d$ are $\gg F_0$, so the count and volume are
$O(V_0)$. For $b\le F_0$ apply the interval estimate successively
in the $k$ variables. Each replacement costs $O(b/F_0)$ times
$V_0/b^k$, since the other intervals each contribute at most
a constant times their scale divided by $b$. Summing over classes
gives \eqref{eq:discrepancy} in both cases.

Modulo any prime $\ell$, failure is a union of $O_n(1)$ affine
subspaces. Indeed it is given by a zero column, rank at most one,
or the vanishing of all pairwise minors in a forbidden set of
labels. The entries and minors are affine in the free variables
in both cases. Each nonempty subspace is proper since there is an
admissible completion. Thus $\gamma_\ell\ll1/\ell$. Moreover the
number of integer tuples failing at this prime is
\begin{equation}\label{eq:oneprime}
 \ll V_0(1/\ell+1/F_0).
\end{equation}
Use one nontrivial linear equation and count a progression in a
variable with nonzero coefficient. In case (1) use $u_r$ if its
coefficient is nonzero, and otherwise count $x_r$ first.

There is a nonzero integer $R_0$ with $\log|R_0|\ll T$ such that
$\gamma_\ell\ll\ell^{-2}$ for $\ell\nmid R_0$.
In case (1) take the product of all minors between fixed columns.
At these primes the fixed directions are distinct, so only a zero
free column can cause failure. In case (2) take $R_0=d\prod_{j\ge3}x_j$.
Now column $1$ is isolated and the other directions are given by
$a/d,u_3/x_3,\ldots,u_r/x_r$. Failure requires at least three of
these values to coincide, a condition of codimension two. It follows
that the sum in \eqref{eq:sievemoment} is
\[ \ll \prod_{\ell\mid R_0}(1+O_n(\ell^{-1/2})) \le \exp(O(\sqrt T)), \]
since $R_0$ has $O(T)$ distinct prime divisors.

It remains to bound failures at primes $\ell>Y$ after the tests
up to $Y$, with $1\le Y\le F_0$. For the prime divisors of $R_0$
use \eqref{eq:oneprime} at total cost $O(TV_0/Y)$.
For the other primes in case (1), a zero free column requires
$g=\gcd(u_r,x_r)>Y$. Since $g$ divides both $x_r$ and $y_r$,
which are nonzero, we have $g\ll\min(X_r,Y_r)$. Applying
\eqref{eq:triangle} to the primitive column divided by $g$ in the
scaled parallelogram gives
\[ \ll\sum_{Y<g\ll\min(X_r,Y_r)}(1+V_0/g^2) \ll V_0/F_0+V_0/Y \]
choices, since $Y_r/d\gg F_0$ and $Y_r\ge X_r$.
In case (2), choose a triple and fix all but one free entry $u_j$
in it, as well as all entries outside the triple. The determinant
of the other two columns is nonzero and has $O(T)$ prime divisors.
Each such prime coprime to $R_0$ fixes $u_j$ in one residue class.
The interval bound again gives $O(TV_0/Y)$ choices in total after
summing over the fixed entries. These bounds prove the lemma.
\end{proof}

\subsection{Cancellation in the real integral}
For the chosen direction $v$, set
$f(u)=e^{-\lambda(u)}(\partial_v\psi)(u)$. The integral in
\eqref{eq:direction} is $e^{-T}$ times the sum of $f(\bh(P)-\vt)$
over the points satisfying the local conditions.

\begin{proof}[Proof of Proposition~\ref{prop:direction}]
Normalize $\|\psi\|_{C^2}\le1$. On each fibre sum $f(\bh(P)-\vt)$
with the conditions $\test$ and \eqref{eq:cut}.
Use the approximation $\widehat y$ of Section~\ref{sec:multi}
with $h=e^{-\zeta T}$, for a small fixed $\zeta>0$. For each class
of the free entries modulo $Q$ passing the tests at the primes
dividing $Q$, the reduction of $P$ modulo $Q$ is defined by
the formulas of Lemma~\ref{lem:local}. Thus the finite test and the
finite part of the approximation are fixed on this class.

Replace $f$ by a step function of mesh $h$ on a fixed box
containing $K_0$ in its interior, taking zero off that box.
The pointwise error from this replacement and the approximation
of $y$ is $O(h^\beta)$, where we take $0<\beta\le1$. The
resulting weights are uniformly bounded. For each residue class
there are $J\ll h^{-N-r}$ pieces of bounded semialgebraic complexity,
by the argument in Section~\ref{sec:multi} and the formula for
$\varpi$. Choose $\zeta$ small enough that
$JQ/F_0\ll q e^{-\sigma T/4}$, using \eqref{eq:mesh}.
Lemmas~\ref{lem:sieve} and~\ref{lem:fibre} replace the sum by the corresponding average
of integrals with error
\[ \ll V_0\left(h^\beta+ e^{O(\sqrt T)}(q e^{-\sigma T/4})^{1/10}\right) \ll V_0 q e^{-c_* T} \]
for some $c_*>0$ independent of $\eps$. This includes restoring
the smooth $f$ in the integrals, keeping $\widehat y$.

Each resulting integral is zero. To see this, fix a residue class
in the average and integrate in the real free entries, denoted by
$\mathbf u$. The class determines only the test and the finite
shifts in this integral. We may integrate over the full real space
with nonzero minors, subject to $P(\bp)\in\test_\infty$ and
\eqref{eq:cut}. Indeed \eqref{eq:outer} holds automatically on
the support, also after translating the argument of $\psi$ by $zv$
for $|z|\le1$. On this domain consider
\[ \int e^{-\lambda(\widehat y-\vt)} \psi(\widehat y-\vt+zv)\dd\mathbf u . \]
In case (1) or (2) let $\mathbf u'$ be the image of $\mathbf u$
under the indicated dilation. It fixes $P(\bp)$ and hence the real
cell and \eqref{eq:cut}. Since
$\widehat y(\mathbf u')=\widehat y(\mathbf u)+zv$ and
$\dd\mathbf u'=e^{z\lambda(v)}\dd\mathbf u$, the integral is
constant in $z$. Differentiating at zero gives precisely the integral of
$f(\widehat y-\vt)$. Differentiation is justified by the common
bounded support in \eqref{eq:outer}.

Finally sum the errors by \eqref{eq:fibres}, divide by $2^{r-1}$
and multiply by $e^{-T}$. Including the cost of \eqref{eq:cut}
gives $O(q e^{-(c_*-k\eps)T}+e^{-\eps T/2})$. Taking
$0<\eps<c_*/(2k)$ proves the proposition.
\end{proof}

\section{Height zeta functions and the counting polynomial}\label{sec:zeta}
\subsection{Continuation in several variables}
We identify $\Pic(X)_\R$ with $\VV^*$, the dual space of $\VV$,
and write $\C^\vee$ for the effective cone. In particular $-K_X$ corresponds to $\lambda$.
For $\xi\in\VV^*_\mathbb C$ consider
\[ Z_{\test}(\xi)=\int_{\VV}e^{-\xi(y)}\dd\mu_{\test}(y) =\sum_{P\in U(\Q)\cap\test}H(P)^{-1}e^{-\xi(\bh(P))}. \]
This converges absolutely for $\Re\xi\in\operatorname{int}\C^\vee$
by the support and local mass bounds for $\mu_{\test}$.
The Laplace transform of the cone in the same region is
\begin{equation}\label{eq:laplace}
 \mathscr L(\xi)=\int_{\C}e^{-\xi(y)}\dd y
   =\frac{2}{\prod_i \xi(e_i)}
        \left(1+\sum_{i=1}^r\frac{\xi(e_i)}{\xi(w_i)}\right)
\end{equation}
by the decomposition of Section~\ref{sec:local}.

\begin{theorem}\label{thm:zeta}
For some $\eta>0$ the function
$\big(\prod_{v\in\Rset}\xi(v)\big) Z_{\test}(\xi)$ is
holomorphic in the tube $\Re\xi+\eta\lambda\in\operatorname{int}\C^\vee$.
It is $O(q(1+\|\xi\|)^{2r+1})$ when $\Re\xi+\eta\lambda$
ranges over a compact subset of $\operatorname{int}\C^\vee$. For every real
$\xi\in\operatorname{int}\C^\vee$ and fixed $\test$,
\begin{equation}\label{eq:residue}
 \lim_{\rho\downarrow0}\rho^r Z_{\test}(\rho\xi)
     =\tau_H(\test)\mathscr L(\xi).
\end{equation}
\end{theorem}

\begin{proof}
Choose a nonnegative smooth function $\phi$ of compact support on
$\VV$ with integral one. Define
\[ \mathfrak m(\vt)=\int \phi(y-\vt)\dd\mu_{\test}(y),\qquad \Phi(\xi)=\int e^{\xi(u)}\phi(u)\dd u. \]
Then $\mathfrak m$ is bounded and supported in a translate of $\C$.
By \eqref{eq:smooth} we have $\mathfrak m(\vt)\to\tau_H(\test)$ as
$\Delta(\vt)\to\infty$. In the domain of convergence Fubini gives
\begin{equation}\label{eq:conv}
 \Phi(\xi) Z_{\test}(\xi)=\int_{\VV}e^{-\xi(\vt)}\mathfrak m(\vt)\dd\vt .
\end{equation}
Replace $\xi$ by $\rho\xi$ and change variables to $t=\rho\vt$.
Then $\mathfrak m(t/\rho)\to\tau_H(\test)\sone_\C(t)$ off the boundary of
$\C$. For $0<\rho\le1$ the supports lie in a common translate of
$\C$. Dominated convergence and $\Phi(0)=1$ prove \eqref{eq:residue}.

For continuation take the product of all the directional derivatives,
$\mathscr D=\prod_{v\in\Rset}\partial_v$, and write
$\phi_\xi(u)=\phi(u)e^{-\xi(u)}$. We claim that
\begin{equation}\label{eq:transform}
 \left(\prod_{v\in\Rset}\xi(v)\right) Z_{\test}(\xi)
 =\int_{\VV} e^{-\xi(\vt)}
       \left(\int_{\VV}(\mathscr D\phi_\xi)(y-\vt)
                          \dd\mu_{\test}(y)\right)\dd\vt .
\end{equation}
Indeed, in the original domain interchange the integrals and use
$u=y-\vt$. Integrating by parts $2r$ times gives
$\int e^{\xi(u)}(\mathscr D\phi_\xi)(u)\dd u
=\prod_v\xi(v)$, proving the claim.

For every $\vt$ one of the derivatives in $\mathscr D$ gives the
saving of Proposition~\ref{prop:direction}. The derivatives commute,
so we may apply all the others first. For bounded $\Re\xi$ the inner
integral is consequently
\[ \ll q(1+\|\xi\|)^{2r+1}e^{-c\lambda(\vt)} . \]
It is entire in $\xi$ and vanishes outside a fixed translate of
$\C$ in the $\vt$ variable. Thus \eqref{eq:transform} converges
locally uniformly in the asserted tube for any $0<\eta<c$. This
also proves the growth estimate.
\end{proof}

\subsection{Restricting to a big class}
Let $D$ be a big line bundle and write $D(y)=y(D)$ as a linear
form. Choose the multiheight so that $\log H_D(P)=D(\bh(P))$.
This is possible for any given metric on $D$ by the same adjustment
as in Section~\ref{sec:integral}, using a vector $y_0$ with $D(y_0)=1$.
Write
\begin{equation}\label{eq:ab}
 a_D=\max_{v\in\Rset}\frac{\lambda(v)}{D(v)},\qquad
 b_D=\dim\{y\in\C:(a_D D-\lambda)(y)=0\}.
\end{equation}
Here $D(v)>0$ on every ray generator. Thus $a_D$ is the least
$a$ such that $aD+K_X$ is effective as a real class. By duality
$b_D$ is the codimension of the smallest face of the effective
cone containing $a_D D+K_X$.

\begin{corollary}\label{cor:pole}
For some $\eta_D>0$ independent of $q,C$ the function
\[ Z_{D,\test}(s)=\sum_{P\in U(\Q)\cap\test}H_D(P)^{-s} =Z_{\test}(sD-\lambda)\qquad(\Re s>a_D) \]
extends meromorphically to $\Re s>a_D-\eta_D$. In this half-plane
its only possible pole is at $a_D$, of order at most $b_D$, and the
order is $b_D$ if $\tau_H(\test)>0$. For $D=-K_X$ we have
\begin{equation}\label{eq:antipole}
 \lim_{s\to1}(s-1)^r Z_{-K_X,\test}(s)
     = (r-1)!\alpha\,\tau_H(\test).
\end{equation}
\end{corollary}
\begin{proof}
Since $a_DD-\lambda$ belongs to $\C^\vee$, the line $sD-\lambda$
lies in the tube of Theorem~\ref{thm:zeta} for $\Re s>a_D-\eta_D$
with $\eta_D>0$ sufficiently small. Decreasing $\eta_D$ if necessary,
we exclude all smaller ratios in \eqref{eq:ab}. For bounded real $\xi$ in the interior of $\C^\vee$,
\eqref{eq:conv} gives $Z_{\test}(\xi)\ll\mathscr L(\xi)$ since
$\Phi(\xi)$ is bounded below and $\mathfrak m$ is bounded on a translate
of $\C$ and zero elsewhere. If $\tau_H(\test)>0$, then $\mathfrak m$ is
bounded below by a positive constant on another translate of $\C$,
so the reverse bound holds for fixed $\test$.

For $s$ real decreasing to $a_D$ we have
$\mathscr L(sD-\lambda)\asymp(s-a_D)^{-b_D}$. Indeed, on each
simplicial cone in \eqref{eq:laplace} the order is the number of
its rays in the face of \eqref{eq:ab}. The maximum is $b_D$, since
the intersections with these cones cover that face. All terms are
positive. Finally \eqref{eq:antipole} follows from \eqref{eq:residue}
and $\mathscr L(\lambda)=\alpha\int_0^\infty e^{-t}t^{r-1}\dd t$.
\end{proof}

In particular, if $\tau_H(\test)>0$, every hyperplane $\xi(v)=0$
in Theorem~\ref{thm:zeta} is a component of the polar divisor.
Indeed take $D=-K_X+\sum_{e:\,\ell_e(v)=0} D_e$, with the sum over
pairs $e=\{i,j\}$, writing $\ell_e=\ell_{ij}$ and $D_e=D_{ij}$.
Then $a_D=1$ and only $v$ attains the maximum in \eqref{eq:ab},
by the description of the rays in Section~\ref{sec:local}.
Corollary~\ref{cor:pole} gives a simple pole there for the height
induced by the given multiheight.

\subsection{The sharp height bound}
\begin{proof}[Proof of Theorems~A and~C]
For a big $D$ with a H\"older metric write $a=a_D$, $b=b_D$ and
let $N_D(B;\test)$ count the points of $U(\Q)\cap\test$ with
$H_D\le B$. Define a polynomial of degree at most $b-1$ by
\begin{equation}\label{eq:poly}
 P_{D,\test}(T)=\operatorname*{Res}_{s=a}
       \frac{Z_{D,\test}(s)e^{(s-a)T}}s .
\end{equation}
Its coefficients are $O(q)$ by Theorem~\ref{thm:zeta} on a fixed
small circle about $a$. For positive $\tau_H(\test)$ the leading
coefficient is positive by Corollary~\ref{cor:pole}. In particular
for $D=-K_X$ the coefficient of $T^{r-1}$ is
$\alpha\,\tau_H(\test)$ by \eqref{eq:antipole}.

We give the passage to a sharp cutoff to track the dependence on
$q$. Choose a nonnegative smooth function $\varphi$ supported on
$[-1,1]$ of integral one, and set
$\widehat\varphi(s)=\int e^{su}\varphi(u)\dd u$.
For $T=\log B$ and $0<h\le1$, Mellin inversion gives
\[ \int N_D(e^{T+hu};\test)\varphi(u)\dd u =\frac1{2\pi i}\int_{\Re s=a+1} Z_{D,\test}(s)e^{sT}\widehat\varphi(hs)\frac{\dd s}{s}. \]
Here the vertical line is oriented upwards. Shift to $\Re s=a-\eta'$
for $0<\eta'<\min(a,\eta_D)$. Off a fixed disc about $a$ the
zeta function is $O(q(1+|s|)^{2r+1})$ in this strip by
Theorem~\ref{thm:zeta}. Repeated integration by parts gives
$\widehat\varphi(hs)\ll_j(1+h|\Im s|)^{-j}$ there for every $j$.
The new line contributes $O(q B^{a-\eta'} h^{-2r-2})$.
The residue is the average of
$e^{a(T+hu)}P_{D,\test}(T+hu)$ against $\varphi(u)\dd u$.
It differs from $B^aP_{D,\test}(T)$ by
$O(q h B^a(1+T)^{b-1})$, also if we first change $T$ by $\pm h$.
These two shifted averages of the count bound $N_D(B;\test)$.
Taking $h=B^{-\eta'/(4r+6)}$ proves, for some $\delta_D>0$,
\begin{equation}\label{eq:polycount}
 N_D(B;\test)=B^a P_{D,\test}(\log B)+O(q B^{a-\delta_D}).
\end{equation}

For $D=-K_X$ write $P_{D,\test}(T)=\sum_{j=0}^{r-1} c_j T^{r-1-j}$.
To prove $c_j\ll(\log(2q))^j$, take
$R=C_2\log(2q)$ with $C_2$ large enough that $q e^{-\delta_D R}\le1$.
At $T=R,2R,\ldots,rR$ the unrestricted estimate and
\eqref{eq:polycount} give $|P_{D,\test}(T)|\ll R^{r-1}$.
Interpolate the polynomial $R^{1-r}P_{D,\test}(Rx)$ at
$x=1,\ldots,r$. Its coefficients $c_jR^{-j}$ are bounded. Hence for
$T\ge R$ the terms with $j\ge2$ and the remainder in \eqref{eq:polycount}
together contribute $O(BT^{r-3}\log^2(2q))$. The bound for
$c_1$ in Corollary~\ref{cor:loglog} below then gives \eqref{eq:distribution}
on dividing by the unrestricted count. For $T<R$ the ratio is
at most one, so the same estimate holds.

Finally, continuous adelic metrics on $D$ can be approximated
uniformly in their logarithmic norm ratios by H\"older metrics.
Indeed approximate the finitely many nonzero log ratios to the
reference metric by Lipschitz functions on the compact real space
and by locally constant functions at the primes. For a total
error at most $\epsilon$, the approximating counts at
$e^{-\epsilon}B$ and $e^\epsilon B$ bound the given count.
In the anticanonical case the local measure of $\test$ also changes
by a factor between $e^{-\epsilon}$ and $e^\epsilon$. Letting
$\epsilon\to0$ proves the formula for these local conditions.
Step approximation on $X(\Ah_\Q)$ gives adelic equidistribution.
For general $D$ and no local conditions, the limsup and liminf of
the count divided by $B^a(\log B)^{b-1}$ are finite and positive
and their ratio is at most $e^{2a\epsilon}$ for every $\epsilon>0$.
This proves the remaining assertion.
\end{proof}

\section{The second coefficient}\label{sec:second}
We compute the coefficient of $B(\log B)^{r-2}$, including its
dependence on local conditions. Fix a H\"older metric on $-K_X$ and
$\test=\test_\infty\times[C]_q$ as in \eqref{eq:uniform}. Write
$\tau=\tau_H(\test)$ and $c_j=c_j(\test)$.

\subsection{Products of frozen variables}
For a pair $e=\{i,j\}$ denote the norm of the canonical section
of $D_e$ at $v$ by $\theta_{e,v}$, using the metrics
inducing $H$ in Section~\ref{sec:integral}. Explicitly,
\[ \theta_{e,\infty}=\theta_{ij}e^{-\ell_e(b_\infty)},\qquad \theta_{e,p}=p^{-h_{e,p}} e^{-\ell_e(b_p)}. \]
Here $h_{e,p}(x)$ is the order of vanishing at $p$ of a local
equation of the closure of $D_e$ on $\X$ evaluated at
$x\in U(\Q_p)$. The complement of $U$ has local measure zero.
Let $\Theta_v$ be the geometric mean, over all cyclic orders
$\omega$, of the norms $\prod_{e\in F_\omega}\theta_{e,v}$ of
the products of the frozen variables. Since a given pair is
adjacent with probability $2/(r-1)$, we have
\[ \Theta_v=\prod_e \theta_{e,v}^{2/(r-1)}. \]
Each side product has degree $-K_X$, so $\Theta_v$ is independent
of how the metric shifts on $-K_X$ were distributed among the
generators of the Picard group.

For $\tau>0$ write $\mathbb E_v$ for expectation in the $v$-coordinate
under the probability measure $\tau_H|_{\test}/\tau$. Let $\gamma_{\rm E}$
denote Euler's constant.

\begin{theorem}\label{thm:second}
If $\tau>0$, then with $c_0=\alpha\tau$ we have
\begin{equation}\label{eq:second}
 \frac{c_1}{(r-1)c_0}
 =r\gamma_{\rm E}-1+\mathbb E_\infty\log\Theta_\infty
  +\sum_p\left(\frac{r\log p}{p-1}+\mathbb E_p\log\Theta_p\right).
\end{equation}
The series converges absolutely. If $\tau=0$, then $c_1=0$.
\end{theorem}

For the reference metric $\Theta_{\infty,0}$ is a normalized
Vandermonde product. Multiplying the formulas of
Section~\ref{sec:local} gives
\[ \Theta_{\infty,0}(z)= \frac{\big|\prod_{1\le i<j\le m}(z_i-z_j)\big|^{2/m}}{h(z)} . \]
For $p\nmid q$ with $b_p=0$, the $p$-th summand in \eqref{eq:second} equals
\[ \frac{\log p}{p-1} \left(r-\frac{2p}{r-1}\sum_e\frac{\#D_e(\F_p)}{\#\X(\F_p)}\right) \]
by the geometric distribution computed below.

The leading coefficient comes from the interior of $\C$. For
the next one we take a limit along each facet. The single minor
defining that facet remains bounded, so its discrete values must
be summed exactly.

\subsection{Fixing several columns}
The following limit will also be used in Section~\ref{sec:end}.
Fix primitive, pairwise nonproportional integral columns including
$v_1=(1,0)$ and $v_2=(a,d)$ with $d>0$, $0\le a<d$. Denote the list
of fixed columns by $\mathbf v$ and the remaining labels by
$J\ne\varnothing$. Choose the free columns independently at each
prime $p$ with respect to Haar probability on $\Z_p^2$. Restrict to arrays admissible at $p$
and push the resulting measure to $X(\Q_p)$ by Lemma~\ref{lem:local}.
Write $\sigma_{p,\mathbf v}$ for this measure and
$\sigma_{\mathbf v}=\prod_p\sigma_{p,\mathbf v}$.
Outside the primes dividing a minor between fixed columns the mass
is $1-O(p^{-2})$, since failure requires a zero column or three
coincident directions, at least two of them free. Thus the product
is defined, with mass zero if a local factor has mass zero.

\begin{lemma}\label{lem:fixed}
Let all $X_j,Y_j$ for $j\in J$ tend to infinity. For admissible
integral completions with nonzero off-diagonal minors, let $w$ be
the finite adelic image of the corresponding point. Then
\[
 \left(\prod_{j\in J}\frac{d}{X_jY_j}\right)
 \sum^{*} f\big((x_j/X_j,y_j/Y_j)_{j\in J},w\big)
 \ \longrightarrow\
 \int f(\mathbf x,w)\dd\mathbf x\dd\sigma_{\mathbf v}(w)
\]
for any bounded compactly supported $f$ on
$\R^{2|J|}\times\X(\Zhat)$ continuous almost everywhere for the
measure on the right. The sum is over the stated completions.
\end{lemma}
\begin{proof}
For finitely many prime tests and a fixed modulus supported on those
primes this is ordinary Riemann summation in each residue class.
Indeed the fixed linear change $(u_j,x_j)\mapsto(x_j,y_j)$ has
absolute determinant $d$, and the scaled lattice meshes tend to
zero. Tuples with a zero minor have negligible density even for
unequal scales. The determinant condition on a free column with
the other column fixed and nonzero is a line, containing
$O(1+X_j+Y_j)$ points of the enclosing integer rectangle in
$x_j,y_j$. A zero column costs only one choice. It remains to bound
the proportion discarded by primes above $P$, first letting the
scales tend to infinity and then $P$.

Take $P$ larger than all the exceptional primes. A column zero
modulo $p>P$ requires $p$ to divide both nonzero $x_j,y_j$, so
costs $O(X_jY_j/p^2)$ choices. For primitive columns a triple with
coincident directions contains at most one fixed column. The
triple argument of Lemma~\ref{lem:tail} applies with
$A_j=X_jY_j$ and scale one for the fixed columns. In detail, let
$A_l\le A_j$ be the two largest scales in the triple. For
$p\le A_l$ apply \eqref{eq:triangle} to both columns, giving a
factor $O(p^{-2})$. For $p>A_l$ the determinant of the two smaller
columns is nonzero of size $O(A_l^2)$, hence has $O(1)$ such prime
factors. At each, \eqref{eq:triangle} for the last column saves a
factor $1/A_l$. This bounds the total normalized loss by
$O(1/P+1/\min_{j\in J}A_j)$, with constants depending on the
fixed columns and the enclosing box. This proves convergence for
continuous tests, and hence for the asserted continuity sets and
functions by weak convergence on compact boxes.
\end{proof}

\subsection{The distribution of a fixed minor}
Now take $e=\{1,2\}$ after relabelling and fix just $v_1,v_2$.
Write $\sigma_{a,d}$ for $\sigma_{\mathbf v}$ and
$\dd\omega_{p,H}=(1-p^{-1})^r\dd\tau_{p,H}$, with $\omega_{p,0}$
for the reference metric. We need the identity of measures
\begin{equation}\label{eq:fixed}
 \dd\beta_{e,d}:=
 \frac1d\sum_{\substack{0\le a<d\\\gcd(a,d)=1}}\dd\sigma_{a,d}
 =\prod_p
 \frac{\sone_{\{h_{e,p}=\operatorname{ord}_p d\}}\dd\omega_{p,0}}
      {(1-p^{-1})p^{-\operatorname{ord}_p d}} .
\end{equation}
Indeed, in the experiment of Lemma~\ref{lem:local} over $\Z_p$
the second column $(a,d)$ is uniform. On admissible lifts the
order of the minor $d$ equals $h_{e,p}$. This follows from
\eqref{eq:z} and primitivity of $Z,W_i$. The $a_i$ are local
equations for the exceptional divisors up to units, and dividing
each difference by the corresponding exceptional factors gives
the equation for its strict transform.

Condition on $\operatorname{ord}_p d=k_0$. For primitive second
columns the measure on $X(\Q_p)$ depends only on $k_0$. Indeed
upper triangular matrices in $\operatorname{GL}_2(\Z_p)$, followed
by rescaling the first column by a unit, act transitively on these
choices. They preserve the distribution of the other columns,
admissibility and the point on $X$. A nonprimitive second column
gives measure zero. The proportion of primitive choices for $a$
is one for $k_0=0$ and $1-p^{-1}$ otherwise. Their product over
the primes is $\varphi(d)/d$. Lemma~\ref{lem:local} and the probability
$(1-p^{-1})p^{-k_0}$ of the conditioning event prove \eqref{eq:fixed}.

\subsection{A limit along a facet}
It suffices to prove the theorem for $\test=\prod_v\test_v$ of
positive mass. Indeed, a union of residue classes is a finite
disjoint union of products by the Chinese remainder theorem.
After multiplication by $c_0$ the formula is additive, since
$\tau\mathbb E_v$ is integration over $\test$. For a nonempty
finite condition and a real condition of measure zero, subtract
the count for the complementary real condition from that for
$X(\R)$ with the same finite condition. Both have positive mass
and identical local integrals, so $c_1=0$ in the difference.

Use $\mathfrak m$ of \eqref{eq:conv} with $\phi$ even.
Let $\kappa$ have all $s_i=1/2$, so
$\ell_e(\kappa)=1$ for every $e$ and $\lambda(\kappa)=r$.
For the facet $F_e=\C\cap\ker\ell_e$ give the hyperplane
$\ker\ell_e$ measure $\dd_e t$ defined by
$\dd y=\dd_e t\dd b$ for $y=t+b\kappa$. Let $\phi_e$ be the
density of the pushforward of $\phi(u)\dd u$ under $\ell_e$.

\begin{lemma}\label{lem:facet}
For $t$ in the relative interior of $F_e$ and $b\in\R$, the
limit $\mathfrak m_e(b)=\lim_{R\to\infty}\mathfrak m(Rt+b\kappa)$ exists and is
independent of $t$. With $b_{\fin}(w)=\sum_p b_p(w_p)$ we have
\begin{align*}
 \mathfrak m_e(b)=\sum_{d\ge1}\frac1d\int_{\test}
  &\phi_e\big(\log d-\log\theta_{e,\infty}(z)
                   +\ell_e(b_{\fin}(w))-b\big)\\[-2pt]
  &{}\cdot e^{-\lambda(b_{\fin}(w))}
     \dd\tau_{\infty,H}(z)\dd\beta_{e,d}(w).
\end{align*}
\end{lemma}
\begin{proof}
Use lifts with $p_{12}=d>0$ and the two fixed columns of
\eqref{eq:fixed}. On the support of the summand defining $\mathfrak m$ we
have $d\ll e^b$ by \eqref{eq:minor}, so only finitely many $a,d$
occur for fixed $b$. Apply Lemma~\ref{lem:fixed} with
\[ X_j=e^{R\ell_{1j}(t)},\qquad Y_j=e^{R\ell_{2j}(t)}\qquad(j\ge3). \]
All tend to infinity. The scaling on these variables is exactly
\eqref{eq:action} by $Rt$, which fixes $d$. The factor
$\prod_j X_jY_j=e^{R\lambda(t)}$ cancels the change in the weight
$e^{-\lambda(y)}$. In the scaled coordinates we are left with the
test $e^{-\lambda(y)}\phi(y-b\kappa)\sone_{\test}(P(\bp),w)$.
It is bounded with bounded support by \eqref{eq:minor}. Outside
the zero minors its only possible discontinuities lie over
$\partial\test_\infty$. This boundary is null by semialgebraicity.
At fixed $d>0$ the map to $z=P(\bp)$ is a submersion, since in
the coordinates of \eqref{eq:jac} fixing $d$ prescribes just one
linear combination of the log scales $\rho$ for each $z$.
Thus Lemma~\ref{lem:fixed} applies. The integral for each $a,d$ uses
$d^{-k}\prod_{j\ge3}\dd x_j\dd y_j$ and $\dd\sigma_{a,d}$.

After summing over $a$, \eqref{eq:fixed} gives $\dd\beta_{e,d}$
and the real density $d^{1-k}\prod_{j\ge3}\dd x_j\dd y_j$.
This is the density of \eqref{eq:measure} at fixed $d$. In
\eqref{eq:jac}, for fixed $z,w$ we have
\[ \ell_e(y)=\log d-\log\theta_{e,\infty}(z)+\ell_e(b_{\fin}(w)), \qquad \dd y=\dd_e t'\,\dd d/d , \]
where $t'=y-\ell_e(y)\kappa$. The $2^{r-1}$ sign choices with
$d>0$ cancel the multiplicity of the integral lifts. Integrating
in $t'$ gives $\phi_e$, and the factor $e^{-\lambda(y)}$ leaves
$\dd\tau_{\infty,H}(z)e^{-\lambda(b_{\fin}(w))}$ in the base.
This gives the formula.
\end{proof}

\subsection{Proof of the coefficient formula}
\begin{proof}[Proof of Theorem~\ref{thm:second}]
First, for $u>0$, \eqref{eq:fixed} and Lemma~\ref{lem:facet} give
\begin{equation}\label{eq:facettransform}
 \int_\R e^{-ub}\mathfrak m_e(b)\dd b
 =\Phi(u\ell_e)\zeta(1+u)\,\mathcal M_e(u),
\end{equation}
where $\zeta$ is the Riemann zeta function and
\[ \mathcal M_e(u)=\tau\,\mathbb E_\infty(\theta_{e,\infty}^u) \prod_p\left(\frac{1-p^{-1-u}}{1-p^{-1}} \mathbb E_p(\theta_{e,p}^u)\right). \]
Indeed, by nonnegativity we may integrate in $b$ first. This gives
$\Phi(u\ell_e)$ and a weight $d^{-1-u}$ including the $1/d$ in the
lemma. The resulting series converges absolutely, as
$\beta_{e,d}$ has mass at most one and the metric shifts are
bounded. At $p$ the
term with $\operatorname{ord}_p d=j$ cancels $p^{-j}$ in
\eqref{eq:fixed}, leaving $p^{-uj}$ and the local metric shifts.
Summing over $j$ gives the local moment divided by $1-p^{-1}$,
from which we extract the Euler factor of $\zeta(1+u)$.

The product for $\mathcal M_e$ is differentiable at zero. To see
this, for $p\nmid q$ with $b_p=0$ write
$\pi_{e,p}=\#D_e(\F_p)/\#\X(\F_p)$, using the closure of $D_e$.
Each such divisor is a projective space or a blow-up of one at
disjoint rational points. Thus $\pi_{e,p}=p^{-1}+O(p^{-2})$.
Smoothness over $\Z_p$ gives
$\Pr(h_{e,p}\ge j)=\pi_{e,p}p^{1-j}$ for $j\ge1$. Hence
\[ \frac{1-p^{-1-u}}{1-p^{-1}}\,\mathbb E_p(\theta_{e,p}^u) =1+\frac{\pi_{e,p}-p^{-1}}{1-p^{-1}}(p^{-u}-1). \]
The product and its derivative converge normally near zero.
The remaining moments are differentiable by boundedness of the
metric shifts, the geometric tail at the remaining primes and
\eqref{eq:minor} at infinity. Restriction to a set of positive
measure increases each absolute moment by at most a fixed factor. In particular
\begin{equation}\label{eq:logmoment}
 \frac{\mathcal M_e'(0)}{\tau}=\mathbb E_\infty\log\theta_{e,\infty}
   +\sum_p\left(\frac{\log p}{p-1}+\mathbb E_p\log\theta_{e,p}\right).
\end{equation}

Every $\vt\in\VV$ can be written $\vt=t+b\kappa$ with
$b=\Delta(\vt)$ and $t\in F_e$ for some $e$, uniquely apart from
ties. Uniformly for $t\in F_e$ we have
\[ \mathfrak m(t+b\kappa)-\tau\sone_{\{b\ge0\}}\ll e^{-c|b|}. \]
For $b\ge0$ this follows from \eqref{eq:smooth} since
$\Delta(t+b\kappa)=b$ and $q$ is fixed. For $b$ sufficiently negative
the difference vanishes by the support bound. This also holds in
the limit of Lemma~\ref{lem:facet}. Subtract $\tau/u$ in
\eqref{eq:facettransform} and let $u\downarrow0$. Since $\phi$ is even
and $\zeta(1+u)=u^{-1}+\gamma_{\rm E}+O(u)$ we obtain
\[ \int_\R \big(\mathfrak m_e(b)-\tau\sone_{\{b\ge0\}}\big)\dd b =\tau\gamma_{\rm E}+\mathcal M_e'(0). \]

In \eqref{eq:conv} at $\xi=u\lambda$, subtract the cone integral
$\tau\mathscr L(u\lambda)$. On each region above, change $t$ to
$t/u$. Multiplication by $u^{r-1}$ cancels the Jacobian on $F_e$.
Dominated convergence, using the uniform bound in $b$, gives
\begin{align*}
 &\lim_{u\downarrow0}u^{r-1}
        \big(Z_{\test}(u\lambda)-\tau\mathscr L(u\lambda)\big)\\
 &\hspace{25mm}=\sum_e\left(\int_{F_e}e^{-\lambda(t)}\dd_e t\right)
                      \big(\tau\gamma_{\rm E}+\mathcal M_e'(0)\big).
\end{align*}
Here $\Phi(u\lambda)=1+O(u^2)$ by evenness. The facet integrals
are equal by permutation symmetry. Their sum is $r\mathscr L(\lambda)$
by using the same decomposition of $\C$ with $b\ge0$ and integrating
$e^{-rb}$. Thus each is $2\mathscr L(\lambda)/(r-1)$.
Use \eqref{eq:logmoment} and the residue formula \eqref{eq:poly}.
The factor $1/s=1-u+O(u^2)$ at $s=1+u$ gives the term $-1$ in
\eqref{eq:second}, proving the formula.
\end{proof}

\begin{corollary}\label{cor:loglog}
Uniformly in $q$ and $C$ we have $c_1(\test)\ll\log\log(3q)$.
For $\test_\infty=X(\R)$ there are arbitrarily large $q$ and
choices of $C$ with $c_1(\test)\gg\log\log(3q)$.
\end{corollary}
\begin{proof}
When $b_p=0$, the unrestricted expectation of $|\log\Theta_p|$ is
$O(\log p/p)$ by the geometric tail. After multiplication by
$\tau$, the restricted expectation has the same bound, uniformly
in the condition. If also $p\nmid q$, the compensated summand is
$O(\log p/p^2)$ by \eqref{eq:logmoment} and the estimate for
$\pi_{e,p}$. The primes with $b_p\ne0$ and the real place
contribute $O(1)$ in total by integrability. Thus
\[ |c_1(\test)|\ll 1+\sum_{p\mid q}\frac{\log p}{p}\ll \log\log(3q). \]
For the last bound split at $\log(3q)$ and use
$\sum_{p\le x}(\log p)/p=\log x+O(1)$. This elementary estimate
follows by counting prime factors in $\lfloor x\rfloor!$ and using
$\sum_{p\le x}\log p\ll x$, obtained from the central binomial
coefficient on dyadic intervals.

For large $x$ take $q=\prod_{x<p\le x^2}p$ and require reduction
away from every $D_e$ at these primes. This has mass $\gg1$,
since the excluded proportion at $p$ is $O(1/p)$ and the sum of
$1/p$ on the interval is bounded by the same elementary estimate.
Now $\log\Theta_p=0$ on the condition for $p\mid q$. The sum of
the corresponding terms in \eqref{eq:second} is $r\log x+O(1)$
and all other terms together are bounded. Since $\log q\ll x^2$,
this proves the lower bound.
\end{proof}

\section{Rational points on subvarieties}\label{sec:end}
\subsection{Forgetting marked points}
The open set $U$ is the moduli space $M_{0,r}$ of $r$ distinct
ordered points of $\PP^1$ up to projective equivalence. In the
coordinates of Section~\ref{sec:integral} the points are
$z_1,\ldots,z_m,\infty$. Fixing the last two at $0,\infty$ leaves
precisely the common scaling of the other coordinates. Equivalently,
the marked points are the directions of the columns of a lift.
Indeed, send the distinguished direction to $\infty$. The differences
of the other affine coordinates are then proportional to
$p_{ij}/(a_i a_j)$, hence to $Z_i-Z_j$ by \eqref{eq:z}.

For a set $I$ of labels with $|I|\le n$, forgetting the labels in
$I$ gives a morphism $U\to M_{0,r-|I|}$. We call a fibre over a
rational point a \emph{rational fibre} of this morphism. It has
dimension $|I|$. For a proper closed subvariety $Y\subset U$
defined over $\Q$, let $d_Y$ be the largest dimension of a
rational fibre contained in $Y$, or zero if none has positive
dimension. Write $N_{H,Y}(B)$ for the count on $Y(\Q)$.

\begin{samepage}
\begin{theorem}\label{thm:subvariety}
If $d_Y=0$, then $N_{H,Y}(B)\ll B^{1-\delta}$ for some $\delta>0$.
If $d_Y>0$, then for a positive constant $c_{H,Y}$,
\[ N_{H,Y}(B)\sim c_{H,Y} B(\log B)^{d_Y-1}. \]
In the latter case
\begin{equation}\label{eq:sumfibres}
 c_{H,Y}=\sum_{F\subseteq Y,\ \dim F=d_Y}c_{H,F}.
\end{equation}
The sum runs over the rational fibres of forgetful maps and converges.
For H\"older metrics the counting polynomial on $Y$ in
\eqref{eq:uniform} then has degree exactly $d_Y-1$.
\end{theorem}
\end{samepage}

Thus a proper closed subvariety of dimension $l\ge1$ contributes
$O(B(\log B)^{l-1})$ points. Every rational fibre of dimension $l$
attains this order. For instance, on $X_3^5$ prescribing a rational
cross-ratio other than $0,1,\infty$ for four labels gives a surface
with a main term of order $B\log B$. A curve contributes order $B$ precisely
when it contains a fibre obtained by moving one label.

\subsection{An upper bound for the pole order}
\begin{proof}[Proof of Theorem~\ref{thm:subvariety}, first part]
Assume the metric is H\"older. Take $\test_\infty=Y(\R)$, $q=1$
and $h=d_Y$. For a fixed
bounded box $K_0$ order the labels as in Section~\ref{sec:direction},
write $T=\lambda(\vt)$ and set $S=\max(0,s_{r-h}(\vt))$. We claim
\begin{equation}\label{eq:subvar}
 \mu_{\test}(\vt+K_0)\ll e^{-c S}
\end{equation}
for some $c>0$. We may assume $S$ large and $\Delta(\vt)\ge-O(1)$.
If $\Delta(\vt)\ge S/2$, this follows from \eqref{eq:window} since
$Y(\R)$ has measure zero.

Otherwise $s_1<S/4$, where $s_i=s_i(\vt)$. Discard points with
$\varpi(P)<e^{-\eps S}$ at cost $O(e^{-\eps S/2})$ by
Corollary~\ref{cor:tail}. Use \eqref{eq:outer} with $\eps S$
in place of $\eps T$. Fix the first $r-h-1$ columns, including
the first three since $h\le n-1$, and all remaining $x_j\ne0$.
For $j\ge r-h$ the free entry $u_j$ varies in an interval of length
$O(Y_j/d)$, with $Y_j/d\gg e^{s_j-s_1}\ge e^{3S/4}$.

As the free entries vary over the reals with all minors nonzero,
the directions $u_j/x_j$ run independently through the allowed
positions. The fixed directions determine a rational point of the
smaller moduli space. Since three of them fix a projective frame,
this parametrizes its entire fibre. By the definition of $h$ the
fibre is not contained in $Y$. Thus some defining equation of $Y$
pulls back to a nonzero polynomial of bounded degree in the free
entries. The degree bound is uniform by \eqref{eq:z}, using
homogeneous equations for the closure of the image of $Y$ in
$\PP^n$. In a product of intervals of lengths at most $L_j\ge1$
the number of integral zeros of a nonzero polynomial of bounded
degree is $O(\prod_j L_j/\min_j L_j)$. This follows by induction,
separating the tuples where the leading coefficient in the last
variable vanishes.

Consequently we save a factor $e^{-3S/4}$ in the volume bound for
the free entries. Summing as in \eqref{eq:fibres} costs at most
$O(e^{T+k\eps S})$ before this saving. Multiplying by $O(e^{-T})$
and choosing $\eps$ small proves \eqref{eq:subvar}.

Cover the $s$ coordinates by unit cubes. On the support of
$\mu_{\test}$ the first $r-h$ ordered coordinates of a cube centre
are $O(1+S)$ in absolute value since $s_1+s_2\ge-O(1)$.
The last $h$ are bounded below. By \eqref{eq:subvar}, for small
$\rho>0$ we get
\[ Z_{-K_X,\test}(1+\rho) =\int e^{-\rho\lambda(y)}\dd\mu_{\test}(y)\ll\rho^{-h}. \]
Indeed the first coordinates give a convergent sum of a polynomial
times $e^{-cS/2}$, and each of the last $h$ gives a geometric sum
of order $1/\rho$. Thus the pole has order at most $h$. Equations
\eqref{eq:poly} and \eqref{eq:polycount} give the desired upper
bound, with zero polynomial if $h=0$.

For $h=0$, comparison with $H_0$ gives the same bound for any
continuous metric.
\end{proof}

\subsection{The contribution of a fibre}
Suppose $h>0$. For each set $I$ of $h$ moving labels, fix two
labels outside $I$ and call them $1,2$. We use the convention
$d=p_{12}>0$ of Lemma~\ref{lem:matrix}. Each list $\mathbf v$ of
fixed columns on the complement of $I$ as in Lemma~\ref{lem:fixed}
determines a rational fibre $F(\mathbf v)$ by their directions.
A fibre determines $I$ uniquely. Indeed a cross-ratio of four
fixed directions is constant, whereas it varies if any of the
four labels is free. There are at least four fixed labels.

Take the moving columns on the unit circle $S^1$ with arc length
measure, denoting the product measure by $\dd\theta$. Write $\bp$
for the resulting array of minors, omitting the null set where
two directions coincide. Define
\[ A_H(\mathbf v)=\int_{(S^1)^I\times\X(\Zhat)} e^{-\lambda(y(\bp,w))}\dd\theta\dd\sigma_{\mathbf v}(w). \]
For each rational fibre $F$ of dimension $h$ we claim
\begin{equation}\label{eq:fibreconstant}
 c_{H,F}=\frac{2^{1-r-h}}{(h-1)!}\sum_{F(\mathbf v)=F}A_H(\mathbf v).
\end{equation}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:subvariety}]
Continue with a H\"older metric and use $\mathfrak m$ in
\eqref{eq:conv} for the condition $Y(\R)$. We compute
$\lim_{\rho\downarrow0}\rho^h\Phi(\rho\lambda)Z_{\test}(\rho\lambda)$.
By \eqref{eq:poly} this is $(h-1)!$ times the coefficient of
$T^{h-1}$ in the counting polynomial, possibly zero.

Split the integral on the right of \eqref{eq:conv} according to
the set $I$ of the $h$ largest $s$ coordinates of $\vt$, ignoring
ties. In this region write
\[ \vt=b+\sum_{i\in I}(\beta_i/\rho)e_i,\qquad s_i(b)=0\ (i\in I),\qquad \rho^h\dd\vt=2\dd b\dd\beta, \]
using ordinary coordinate measures on the remaining $s_j(b)$ and
the $\beta_i$. On the support of $\mathfrak m$ we have $\beta_i\ge-O(\rho)$.
Thus for almost every $\beta$ outside the positive orthant the
integrand vanishes for all small $\rho$.
Moreover \eqref{eq:subvar} gives $\mathfrak m(\vt)\ll e^{-c'\|b\|}$
for some $c'>0$, since $\|b\|\ll 1+S$ there. Thus
$e^{-\rho\lambda(b)-2\sum_{i\in I}\beta_i}\mathfrak m(\vt)$ on this
region has an integrable majorant independent of small $\rho$.

Fix $b$ and all $\beta_i>0$. Set $B_i=e^{\beta_i/\rho}$. By
\eqref{eq:minor}, the minors between fixed labels are bounded
in terms of $b$ on the support of the test. Hence only finitely
many lists $\mathbf v$ occur, by Lemma~\ref{lem:matrix}. The
entries of each moving column are $O_b(B_i)$. If
$F(\mathbf v)\nsubseteq Y$, the polynomial argument above saves
a factor $1/\min_{i\in I}B_i$ after we fix all $x_i$ of the moving columns.
As the weight is $O_b(\prod_{i\in I} B_i^{-2})$, these lists give
a vanishing contribution.

For all other lists apply Lemma~\ref{lem:fixed} with $X_i=Y_i=B_i$.
Dividing each moving column by $B_i$ removes the translation
$(\beta_i/\rho)e_i$ from $y$ by \eqref{eq:action}. The volume factors
$B_i^2$ cancel the change in $e^{-\lambda(y)}$, and
$\dd x_i\dd y_i/d$ is plane area $\dd v_i$ in the scaled column.
The test in the scaled variables is bounded with bounded support
by \eqref{eq:minor} and continuous away from zero minors. Thus
\[
 \lim_{\rho\downarrow0}\mathfrak m(\vt)
 =2^{1-r}\!\!\sum_{F(\mathbf v)\subseteq Y}\int
    e^{-\lambda(y(\bp,w))}\phi(y(\bp,w)-b)
       \prod_{i\in I}\dd v_i\dd\sigma_{\mathbf v}(w),
\]
where the sum is for this $I$. The sign factor comes from using
only lifts with $d>0$. The limit is independent of the $\beta_i$.

Dominated convergence now gives a factor $2^{1-h}$ from the
Jacobian and integration in the $\beta_i>0$. In the remaining
nonnegative integrals write $v_i=e^{t_i}\theta_i$ in polar
coordinates. The area factors $e^{2t_i}$ cancel the change in
the weight. At fixed angles and $w$ the integral of $\phi$ in
$b$ and the $t_i$ is $1/2$, since $\dd y=2\dd s$. Consequently the
coefficient of $T^{h-1}$ is
\[ \frac{2^{1-r-h}}{(h-1)!}\sum_{|I|=h}\sum_{F(\mathbf v)\subseteq Y} A_H(\mathbf v). \]
The pole bound gives convergence. For $Y=F$ this
gives \eqref{eq:fibreconstant}, since $F$ is an open subset of
$(\PP^1)^h$ and hence irreducible.
The coefficient is positive for every rational fibre. Indeed
complete its fixed directions by distinct rational directions and
take an admissible lift. The resulting list has positive local
mass at every prime by openness, so $\sigma_{\mathbf v}$ has
positive mass. Grouping by fibres proves \eqref{eq:sumfibres} and
the asserted degree for general $Y$.

Finally approximate a continuous metric as in Theorem~C.
A total error $\epsilon$ in the log norms changes the integrals
$A_H(\mathbf v)$ by factors between $e^{-\epsilon}$ and
$e^\epsilon$, uniformly in $\mathbf v$. The same comparison
at $e^{\pm\epsilon}B$ for the counts gives the asymptotic and
both coefficient formulas by letting $\epsilon\to0$.
\end{proof}

\subsection{A curve on the threefold}
On $X_3^5$ take the fibre $F$ with marked points $1,-1,2,t,0,\infty$,
where $t$ varies. For $t=a/b$ in lowest terms with $b>0$, take
$z=(b,-b,2b,a,0)$. Then $g_4=b$ and all other $g_i$ are one.
From \eqref{eq:h} we obtain $\sqrt{H_0}=b f(t)$, where, by
reflection about $1/2$,
\[ f(t)=f(1-t),\qquad f(t)=\begin{cases}4&1/2\le t\le 1,\\ 2(t+1)&1\le t\le 2,\\ 3t&t\ge 2.\end{cases} \]
The region $b>0$, $b f(a/b)\le1$ in the real $(a,b)$-plane has area
\[ V_F=\tfrac12\int_\R f(t)^{-2}\dd t=\tfrac1{32}+\tfrac1{24}+\tfrac1{18}=\tfrac{37}{288}. \]
By M\"obius inversion the primitive pairs in its $\sqrt B$-dilate
give $N_{H_0,F}(B)\sim V_F B/\zeta(2)$, since the four excluded
directions remove only finitely many primitive pairs.

We can also compute \eqref{eq:fibreconstant} directly. Use $\infty,0$
as the first pair. Every list of positive mass occurs in an
integral lift by Lemma~\ref{lem:fixed}. By the values of the $g_i$
and Lemma~\ref{lem:lift}, the fixed columns are
\[ (1,0),\quad(0,1),\quad \eps_1(\eta,1),\quad \eps_2(-\eta,1),\quad \eps_3(2\eta,1), \]
with four independent signs $\eta,\eps_1,\eps_2,\eps_3$.
At every prime the four fixed finite directions have multiplicity
at most two. Thus only primitivity is required of the moving
column, giving finite mass $1/\zeta(2)$. For a real moving column $(u,x)$
we have $\sqrt{\HH}=|x|f(\eta u/x)$. The full unit region has area
$2V_F$, so polar integration gives $4V_F$ for the circle integral
of $\HH^{-1}$. Hence \eqref{eq:fibreconstant} gives
$c_{H_0,F}=2^{-6}\cdot16\cdot4V_F/\zeta(2)=37/(48\pi^2)$.

\subsection{The removed divisors}
\begin{proposition}
Every nonempty Zariski open part of a component of $X\setminus U$
contributes $\gg B^{n/(n-1)}$ points of anticanonical height at most $B$.
\end{proposition}
\begin{proof}
It suffices to work with $H_0$ since the ratio of heights is bounded.
There are $\gg_n M^n$ pairwise coprime tuples $(t_1,\ldots,t_n)$ in
$[M,2M]^n$ for large $M$. Indeed the proportion of residue classes
at $\ell$ with at most one entry divisible by $\ell$ is
$(1-\ell^{-1})^{n-1}(1+(n-1)/\ell)=1+O_n(\ell^{-2})$.
For primes up to a fixed $P$ the limiting density is the product
of these factors by the Chinese remainder theorem. Larger primes
exclude $O_n(M^n\sum_{\ell>P}\ell^{-2})$ tuples by counting pairs
of multiples. Take $P$ large. We may also avoid the zeros of a
fixed nonzero polynomial, which cost $O(M^{n-1})$ by induction.

On $E_i\simeq\PP^{n-1}$ the restriction of $-K_X$ is
$\mathcal O(n-1)$. The tuples just counted give distinct points in
any prescribed dense open of $E_i$, of height $O(M^{n-1})$.
For a hyperplane component permute the finite labels and subtract
the last coordinate from all coordinates to restore $z_m=0$.
This integral change of frame preserves all differences up to
permutation and hence $H_0$. We may take $z_{m-1}=z_m=0$.
For a tuple as above set $Q=\prod_i t_i$ and
$z_i=Q/t_i$ for $1\le i\le n$. These coordinates are primitive by
pairwise coprimality. They give distinct points, since on the torus
of the hyperplane the map is projective coordinatewise inversion.
We may therefore avoid any prescribed proper closed subset by the
polynomial exclusion above. For $i\le n$ we have $g_i=t_i$ by the
two zero entries, and $g_{m-1}=g_m=1$. Using \eqref{eq:h} gives
\[ H_0(P)\le R(z)^{n+1}/Q^{n-1}\ll M^{(n-1)(n+1)-n(n-1)}=M^{n-1}. \]
Take $M$ a sufficiently small fixed multiple of $B^{1/(n-1)}$.
\end{proof}

\appendix
\section{Real masses and the two lowest dimensions}\label{app:low}
\subsection{The real mass for the reference metric}
\begin{lemma}\label{lem:gaps}
For the reference height,
\[ \tau_{\infty,0}(X(\R))=\frac{(n+2)!}{2(n-2)!}\int_0^1(-\log t)(1-t)^{n-3}\dd t. \]
\end{lemma}
\begin{proof}
Order the $m$ finite values on the real line. With $z_m=0$ and
$z_1>0$ temporarily variable, there are $m!/2$ orders.
In each, the $k=n+1$ consecutive gaps are positive coordinates
with absolute Jacobian one, since positions can be recovered by
summing gaps in both directions from zero. Write the gaps as
$R u_1,\dots,R u_k$, where $R$ is the range and $\sum_j u_j=1$.
Let $\dd u=\dd u_1\cdots\dd u_{k-1}$. The volume element is
$R^n\dd R\dd u$. Only deletion of an extreme value decreases the
range, so
\[ h=R^{n+1}\big((1-u_1)(1-u_k)\big)^{n-1}. \]
If $v$ denotes the sum of the $u_j$ between $0$ and $z_1$, then
$z_1=Rv$. Replacing $R$ by $z_1$ at fixed $u$ gives
$\dd R/R=\dd z_1/z_1$. The induced change of variables at $z_1=1$
therefore satisfies
\[ \frac{\dd z}{h(z)}=\frac{\dd u}{((1-u_1)(1-u_k))^{n-1}}. \]

For the reference mass integrate over the middle gaps.
With $a=u_1$, $b=u_k$ this gives
\[ \tau_{\infty,0}(X(\R))=\frac{m!}{2(n-2)!}\int_{\substack{a,b>0\\a+b<1}}\frac{(1-a-b)^{n-2}}{(1-a)^{n-1}(1-b)^{n-1}}\dd a\dd b . \]
Set $x=a/(1-a)$ and $y=b/(1-b)$. The integrand with its differentials
becomes $(1-xy)^{n-2}\dd x\dd y/((1+x)(1+y))$ on $xy<1$.
Now take $t=xy$ and use
\[ \int_0^\infty\frac{\dd x}{(1+x)(x+t)}=\frac{-\log t}{1-t}\qquad(0<t<1). \]
This gives the asserted integral. Its value before multiplication by
the prefactor is $\sum_{j\ge1}j^{-2}=\pi^2/6$ for $n=2$ and one for
$n=3$. The corresponding real masses are $2\pi^2$ and $60$.
In general for $n\ge3$ the integral equals
$(n-2)^{-1}\sum_{j=1}^{n-2}1/j$, by integration by parts.
\end{proof}

\subsection{The first two coefficients for the reference height}
We take the reference height $H_0$ without local conditions.
Write $\sigma_{\fin}=\prod_p\sigma_p$. Lemma~\ref{lem:gaps} gives
$c_0=\pi^2\sigma_{\fin}/72$ for $n=2$ and
$c_0=5\sigma_{\fin}/128$ for $n=3$.

\begin{proposition}\label{prop:low}
For $n=2$ and $n=3$, respectively, the second coefficient satisfies
\begin{align*}
 \frac{c_1}{4c_0}
   &=5\gamma_{\rm E}-1-\frac{15\zeta(3)}{\pi^2}
      +\sum_p\frac{5(4p+1)\log p}{(p-1)(p^2+5p+1)},\\
 \frac{c_1}{5c_0}
   &=6\gamma_{\rm E}-1+\frac{\pi^2-24}{5}
      +\sum_p\frac{6(3p^2+5p+1)\log p}
                          {(p-1)(p^3+6p^2+6p+1)} .
\end{align*}
\end{proposition}
\begin{proof}
Over $\F_p$ each exceptional divisor has $1+p+\cdots+p^{n-1}$
points. A hyperplane divisor has $n(p+\cdots+p^{n-2})$ more,
with the empty sum interpreted as zero. Substitution into the
model formula after Theorem~\ref{thm:second} gives the prime sums.

To evaluate $\mathbb E_\infty\log\Theta_{\infty,0}$ use the
normalized gaps of Lemma~\ref{lem:gaps}. For $n=2$ call them
$a,b,c$ in order. Writing $I(f)$ for the integral of $f$ against
$\dd a\dd c/((1-a)(1-c))$, we have $I(1)=\zeta(2)$ and
\[ 2\log\Theta_{\infty,0}=\log(abc)-\log((1-a)(1-c)). \]
The marginal densities of $a$ and $b$ at $t$ are $-\log t/(1-t)$
and $-2\log t/(1+t)$, respectively, by integration over the other
gap. Expanding the denominators as geometric series gives
\[ I(\log a)=-2\zeta(3),\qquad I(\log(1-a))=-\zeta(3),\qquad I(\log b)=-3\zeta(3). \]
For the middle identity first replace $t$ by $1-t$ and expand
$-\log(1-t)$. Reversal symmetry gives the first formula.

For $n=3$ call the gaps $a,b,c,d$ and use $I$ for integration
against $\dd a\dd b\dd d/((1-a)(1-d))^2$, of total mass one.
Set $x=b+c$. Integrating over $b$ and then over $d$ gives the
density $(t-1-\log t)/(1-t)^2$ for $a=t$. The density of
$a+b=t$ is one, since $\int_0^t(1-a)^{-2}\dd a=t/(1-t)$
and the integral in $d$ up to $1-t$ is its reciprocal.
The density of $x=t$ is
\[ t\int_0^{1-t}\frac{\dd a}{(1-a)^2(a+t)^2} =\frac{2(1-t)}{(1+t)^2}-\frac{4t\log t}{(1+t)^3}. \]
Thus
\[ I(\log a)=-\zeta(2),\qquad I(\log(1-a))=1-\zeta(2),\qquad I(\log x)=-\zeta(2). \]
Expand $(1-t)^{-2}$ for the first identity. For the second, replace
$t$ by $1-t$ and expand $-t-\log(1-t)$. For the last, integrate by parts using
$(t^2/(1+t)^2)'=2t/(1+t)^3$ to obtain
$2\int_0^1 \log t\,\dd t/(1+t)=-\zeta(2)$.
Since $b$ is uniform in $(0,x)$ for fixed $a,d$, we have
$I(\log b)=I(\log x)-1$. Taking logarithms in the Vandermonde
formula and using reversal symmetry gives
\begin{align*}
 \tfrac52 I(\log\Theta_{\infty,0})
 &=2I(\log a)+2I(\log b)+2I(\log(a+b))+I(\log x)-8I(\log(1-a))\\
 &=3\zeta(2)-12 .
\end{align*}
The second formula follows from \eqref{eq:second}.
\end{proof}

\subsection{The quintic del Pezzo surface}
The twelve cubics for $n=2$ in \cite[(1.1)]{BD} are, up to signs,
the products of successive differences along paths through the four
values $z_1,z_2,z_3,0$, with paths identified under reversal.
Order the values as $a<b<c<d$. The largest absolute product is
$(c-a)(d-a)(d-b)=h(z)$, attained along $c,a,d,b$. Indeed, the
three edges include distinct ones avoiding $a$ and $d$, respectively.
Their lengths are at most $d-b$ and $c-a$, and the third has length
at most $d-a$.

Closing a path through the distinguished label gives a pentagon.
On an admissible lift its boundary product is the absolute cubic
value divided by $G(z)$ by \eqref{eq:z}. At each prime every
direction occurs at most twice. Group equal directions together
and read the five positions in steps of two modulo five.
Neighbours then have distinct directions, so this product is a unit.
Hence the gcd is $G(z)$, proving equality of the heights.

\subsection{The Segre cubic}
For $n=3$ we have
\[ \sigma_{\fin}=\prod_p(1-p^{-1})^6 \left(1+\frac6p+\frac6{p^2}+\frac1{p^3}\right). \]
A \emph{perfect matching} partitions the six labels into pairs.
The product of the absolute minors in a matching equals
$|(Z_i-Z_j)(Z_b-Z_c)|/|A|$ for the two finite pairs $ij,bc$.
For four ordered values the crossing product dominates the other
two by direct subtraction. Moving the two lower values down or
the two upper values up increases it. Thus the maximum over matchings
is $R_{\min}R_{\max}/|A|$, where we omit the smallest and largest
values respectively. Its square is $\HH(\bp)$. At each prime the
directions of an admissible lift have multiplicity at most three.
Grouping equal directions and pairing opposite positions gives
a matching of units. The matching coordinates are therefore primitive.

Use the model of \cite{B07} with equations
\[ \Phi=\xi_1+\xi_2+\xi_3-\xi_4-\xi_5-\xi_6=0,\qquad \Psi=\xi_1\xi_2\xi_3-\xi_4\xi_5\xi_6=0. \]
Set $\mathcal N(\xi)=\max(\max_i|\xi_i|,\max_{i\le3<j}|\xi_i-\xi_j|)$
and work where these fifteen forms are nonzero. For $(a:b:c:d)\in\PP^3$ take
\[ Q=\big(d(c-b),\,c(a-b),\,a(d-b),\,d(a-b),\,a(c-b),\,c(d-b)\big). \]
These are the even and odd permutation products of the singular
matrix with rows $(u-b,u,1)$ for $u=a,c,d$, giving both equations.
The cross differences are $d(c-a)$, $(d-a)(c-b)$, $b(c-d)$ and
their cyclic translates in $a,c,d$. Thus for primitive coordinates
the fifteen forms on $Q/G$ are the matching products up to signs.
In particular $Q/G$ is primitive and $\mathcal N(Q/G)=\sqrt{H_0}$.

Here $\Delta_\xi=\xi_1\xi_2-\xi_4\xi_5\ne0$, since otherwise
$\xi_3=\xi_6$. Taking $a=1$ gives the inverse
\[ d=\xi_1/\xi_5,\qquad c=d\xi_2/\xi_4,\qquad b=(\xi_1-c\xi_4)/(\xi_1-\xi_4). \]
Indeed $c\ne1$ implies $c\ne b$. With $t=\xi_5/(c-b)$, the entries
$1,2,4,5$ of $tQ(1,b,c,d)$ agree with those of $\xi$. The equations
determine $\xi_3,\xi_6$ uniquely, and nonvanishing gives a point of $U$.

\subsection{The real measure and the projective count}

Let $I(N)$ be the absolute Leray integral on the full cone
$\Phi=\Psi=0$ with $N(\xi)\le1$ for a real norm $N$, as in
\cite[(1.29)--(1.32)]{B07m}. Eliminating $\xi_3,\xi_6$ divides the
coordinate measure by $|\Delta_\xi|$. For $\xi=tQ(1,b,c,d)$ we obtain
\[ \det\frac{\partial(\xi_1,\xi_2,\xi_4,\xi_5)}{\partial(t,b,c,d)}=-t\Delta_\xi. \]
The omitted hyperplane sections have measure zero. Integrating
$|t|\dd t$ over $|t|\le1/N(Q)$ gives
$I(N)=\int_{\R^3}N(Q(1,b,c,d))^{-2}\dd b\dd c\dd d$.
In particular $I(\mathcal N)=60$ by Lemma~\ref{lem:gaps}, since
$\mathcal N(Q)^2=h(1,b,c,d,0)$.

Writing $x=(a,b,c,d)$, the quadrics $x_i(x_j-x_k)$ for distinct
indices are among the fifteen forms. They cut out precisely the
five centres. Their linear parts span at each centre,
using $x_j(x_i-x_k)$ at the $i$th coordinate point and differences
at the all-ones point. Thus $[Q]$ extends to $X$, and
$(N/\mathcal N)^2\circ[Q]$ is positive and Lipschitz on $X(\R)$.

If $M$ bounds $N$ on a primitive representative,
Theorem~A with $B=M^2$ gives the projective count
\[ M^2 P_N(\log M)+O_N(M^{2-\delta'}) . \]
Here $\delta'>0$ and $P_N$ has degree five and leading coefficient
$2^5\alpha I(N)\sigma_{\fin}=I(N)\sigma_{\fin}/48$.
For $\mathcal N$ we have $P_{\mathcal N}(T)=P_{H_0}(2T)$.
Counting both primitive signs doubles the polynomial.

To compare with the posted manuscript \cite[(1.33)--(1.34)]{B07m},
write $t_0=y(L)$ and $t_i=y(E_i)$. Then
\[ \lambda=4t_0-2\sum_{i=1}^5 t_i,\qquad \dd y=\tfrac14\dd\lambda\dd t_1\cdots\dd t_5. \]
At $\lambda=1$ the variables $u_i=2t_i\ge0$ satisfy
$u_i+u_j+u_k-u_l-u_h\le1$ for every permutation $i,j,k,l,h$.
For $u_1\le\cdots\le u_5$ the strongest inequality has coefficients
$1,2,3,2,1$ in the successive differences starting at zero.
The full polytope has volume $5!/(5!\cdot12)=1/12$, giving
$\alpha=1/(4\cdot 2^5\cdot12)=1/1536$.
Eliminating $t_0$ gives the factor $1/4$, half that in
\cite[(1.34)]{B07m}.

\section*{Declaration of generative AI and AI-assisted technologies}
ChatGPT Astra 6.2 and 6.3 was used to develop and check the arguments and revise the exposition.
That author takes full responsibility for the mathematical content.

\end{document}